\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows}
\usepackage{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A sharp extremal product theorem for packing triple systems},pdfauthor={Hui Li}}
\tikzset{
  gtvertex/.style={circle,fill=black,inner sep=1.7pt,outer sep=0pt},
  gtopen/.style={circle,draw=black,fill=white,line width=.7pt,inner sep=2pt,outer sep=0pt},
  gtset/.style={draw=black!65,rounded corners=5pt,line width=.55pt},
  gtmap/.style={->,>=stealth,line width=.65pt},
  gtmatched/.style={line width=1.35pt},
  gtunmatched/.style={line width=.65pt,dashed}
}
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\Pr}
\newcommand{\eps}{\varepsilon}
\newcommand{\Del}{\Delta_1}

\newcommand{\QQ}{\mathcal Q}
\newcommand{\Vplus}{V_+}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\odd}{odd}
\title{A sharp extremal product theorem for packing triple systems}
\author{Hui Li\thanks{Corresponding author. Email: \texttt{1219206575@qq.com}.}\\[4pt]
  {\small School of Mathematics and Statistics, Ningxia University}\\
  {\small Yinchuan, China 750021}}
\date{December 31, 2026}
\begin{document}
\maketitle\thispagestyle{plain}
\begin{abstract}
Two $n$-vertex triple systems, or simple $3$-uniform hypergraphs, pack if a vertex bijection makes their edge sets disjoint. The elementary sufficient condition is that the product of their sizes is less than $\binom n3$. We determine the next asymptotic term after excluding three natural obstructions: a complete system against a nonempty system, a system containing a full vertex-star against one without isolated vertices, and a system containing a full pair-star against one in which every vertex pair lies in an edge. For every $\varepsilon>0$ and all sufficiently large $n$, every nonexceptional pair with product at most $[1+(3-\varepsilon)n^{-1/3}]\binom n3$ packs. We construct nonexceptional nonpacking pairs at every sufficiently large order with product at most $[1+3n^{-1/3}+O(n^{-2/3})]\binom n3$. Thus the minimum product is $\binom n3+(1/2+o(1))n^{8/3}$. The proof combines a structural reduction to a full pair-star, a sharp two-colour graph packing theorem based on matching deficiency and short augmenting paths, and a random-set alteration that accommodates arbitrary additional triples.
\end{abstract}
\medskip
\noindent\textbf{Keywords:} hypergraph packing, triple systems, extremal products, edge-coloured matchings.
\par\smallskip
\par\noindent\textbf{2020 Mathematics Subject Classification.} 05C65, 05C70, 05B40.
\section{Introduction and main results}\label{sec:introduction}\label{sec:results}
Packing asks whether two hypergraphs can be placed on the same vertex set with no common edge. We study the least product of sizes that can prevent a packing of two triple systems, after excluding the obstructions arising from complete hypergraphs and full stars. Our main result determines the first asymptotic term beyond the elementary expectation bound.

All hypergraphs are finite and simple, and we retain isolated vertices. For a finite set $V$ and a nonnegative integer $j$, write $\binom Vj$ for its family of $j$-element subsets, with $\binom Vj=\varnothing$ when $j>|V|$. For an integer $r\ge2$, an \emph{$r$-uniform hypergraph} $H$ has vertex set $V(H)$ and edge set $E(H)\subseteq\binom{V(H)}r$. Its \emph{order} is $|V(H)|$, and its \emph{size} is $e(H)=|E(H)|$. A \emph{triple system} is a $3$-uniform hypergraph. We write $K_n^{(r)}$ for the complete $r$-uniform hypergraph and $K_n$ for the complete graph. The triple systems in a packing statement have common order at least three, although their induced subhypergraphs may have fewer vertices.

Two $n$-vertex $r$-uniform hypergraphs $H_1,H_2$ \emph{pack} if there is a bijection $\phi:V(H_1)\to V(H_2)$ such that $\phi(e)\notin E(H_2)$ for every $e\in E(H_1)$. Here $\phi(e)=\{\phi(v):v\in e\}$, and for an edge family $\mathcal F$ we put $\phi(\mathcal F)=\{\phi(e):e\in\mathcal F\}$. Equivalently, $H_1$ has a copy in the complement $\overline{H_2}$, whose edge set is $\binom{V(H_2)}r\setminus E(H_2)$. We do not require copies to be induced. For $n\ge r$, a uniformly random bijection produces $e(H_1)e(H_2)/\binom nr$ common edges in expectation. Consequently,
\begin{equation}\label{eq:intro-basic}
 e(H_1)e(H_2)<\binom nr\quad\Longrightarrow\quad H_1,H_2\text{ pack}.
\end{equation}
Sauer and Spencer~\cite{SS} proved the corresponding graph product theorem. Naroski~\cite[Theorem~1]{Naroski} extended the product condition to nonuniform hypergraphs.

Kostochka and Yu~\cite[Theorem~6]{KY} classified the nonpacking graph pairs with product at most $(1-\varepsilon)n^2$, for each fixed $\varepsilon>0$ and sufficiently large $n$. Their exceptions are a complete graph against one edge, a graph with a universal vertex against a graph without isolated vertices, and a triangle against a graph of stability number two. Isolated vertices are retained in each case. A universal vertex is adjacent to every other vertex, and a stable set contains no adjacent pair.

For hypergraphs, Naroski~\cite{Naroski} and Kostochka, Stocker and Hamburger~\cite{KSH} established additive packing conditions. Konarski, Wo\'zniak and \.Zak~\cite{KWZ} studied the minimum sum of sizes of nonpacking uniform hypergraphs. R\"odl, Ruci\'nski and Taraz~\cite{RRT} obtained packing conditions involving degrees, and Lu and Sz\'ekely~\cite{LS} applied the local lemma in spaces of random injections to hypergraph packing. For triple systems, we obtain a product threshold together with a classification of the exceptions, and determine its second-order term.

For an $r$-uniform hypergraph $H$ and a vertex subset $S\subseteq V(H)$ with $1\le |S|<r$, define
\[
 d_H(S)=\bigl|\{e\in E(H):S\subseteq e\}\bigr|.
\]
For distinct vertices $u,v$, a \emph{vertex pair} is the unordered two-element set $\{u,v\}$, abbreviated to $uv$. For three distinct vertices $u,v,w$, we likewise abbreviate $\{u,v,w\}$ to $uvw$. We write $d_H(v)=d_H(\{v\})$ for the vertex degree. For a triple system we also write $d_H(uv)=d_H(\{u,v\})$ for the pair codegree. A vertex pair may lie in several triples or in none. We call it \emph{uncovered} when its codegree is zero. For $1\le i<r$ with $i\le |V(H)|$, put
\[
 \Delta_i(H)=\max_{S\in\binom{V(H)}i}d_H(S),
 \qquad
 \delta_i(H)=\min_{S\in\binom{V(H)}i}d_H(S).
\]
The extrema range over all $i$-element vertex subsets, including those contained in no edge. A vertex is isolated precisely when its degree is zero. For a triple system, $\delta_1(H)\ge1$ means that there are no isolated vertices, and $\delta_2(H)\ge1$ means that every vertex pair belongs to at least one triple.

For distinct $a,b$ in an $n$-vertex set $V$, define the \emph{full vertex-star} $S_a$ and \emph{full pair-star} $S_{ab}$ by the edge families
\[
 S_a=\{\{a,x,y\}:\{x,y\}\in\tbinom{V\setminus\{a\}}2\},
 \qquad
 S_{ab}=\{\{a,b,x\}:x\in V\setminus\{a,b\}\},
\]
regarded as triple systems on $V$. Their sizes are $\binom{n-1}{2}$ and $n-2$. Accordingly, $\Delta_1(H)=\binom{n-1}{2}$ means that $H$ contains a full vertex-star, and $\Delta_2(H)=n-2$ means that it contains a full pair-star. Such stars cannot pack with a triple system having, respectively, no isolated vertices or no uncovered pairs. These obstructions attain the elementary product $\binom n3$ when the other system is, respectively, a perfect matching (disjoint triples covering all vertices) or a Steiner triple system (each vertex pair lies in exactly one triple), whenever these systems exist. Naroski~\cite[p.~654]{Naroski} described the pair-star obstruction more generally for uniform hypergraphs using Steiner systems. Adding edges preserves each obstruction. We therefore exclude the full families when defining the extremal product below.

\begin{theorem}[Sharp product threshold with classified exceptions]\label{thm:classification}
For every $\eps>0$ there is $n_0=n_0(\eps)$ such that, for all $n\ge n_0$, the following holds. Let $H_1,H_2$ be $n$-vertex triple systems satisfying
\begin{equation}\label{eq:mainthreshold}
 e(H_1)e(H_2)\le[1+(3-\eps)n^{-1/3}]\binom{n}{3}.
\end{equation}
If they do not pack, then, after interchanging them if necessary, at least one of the following holds:
\begin{enumerate}[label=(\roman*),itemsep=3pt]
\item $H_1=K_n^{(3)}$ and $e(H_2)=1$.
\item $\Delta_1(H_1)=\binom{n-1}{2}$ and $\delta_1(H_2)\ge1$.
\item $\Delta_2(H_1)=n-2$ and $\delta_2(H_2)\ge1$.
\end{enumerate}
Conversely, each condition prevents a packing.
\end{theorem}

\begin{definition}\label{def:exceptional}
At arbitrary products, a pair $(H,G)$ of $n$-vertex triple systems is \emph{exceptional} if, after interchanging $H$ and $G$, one is complete and the other has at least one edge, or condition~(ii) or~(iii) of Theorem~\ref{thm:classification} holds. A pair not satisfying this definition is \emph{nonexceptional}.
\end{definition}
The exceptional families may overlap, and the star conditions allow additional edges. Under~\eqref{eq:mainthreshold}, a complete system can occur in a nonpacking pair only against a single edge for sufficiently large $n$, since the product is below $2\binom n3$. The next theorem shows that the coefficient $3$ cannot be improved.

\begin{theorem}[Sharpness at every sufficiently large order]\label{thm:upper}
There are absolute constants $C,n_1$ such that, for every $n\ge n_1$, there exist nonexceptional nonpacking $n$-vertex triple systems with
\begin{equation}\label{eq:upperthreshold}
 e(H_1)e(H_2)\le[1+3n^{-1/3}+Cn^{-2/3}]\binom{n}{3}.
\end{equation}
\end{theorem}

For sufficiently large $n$, define
\begin{equation}\label{eq:Pi-def}
 \Pi_3(n)=\min_{\substack{H,G\text{ are nonexceptional nonpacking}\\
                         n\text{-vertex triple systems}}}e(H)e(G),
 \qquad \Gamma_n=\frac{\Pi_3(n)}{\binom n3}-1.
\end{equation}
The construction in Theorem~\ref{thm:upper} makes this family nonempty. As $n\to\infty$, the two theorems give
\begin{equation}\label{eq:sharp-gap}
 \Gamma_n=(3+o(1))n^{-1/3},\qquad
 \Pi_3(n)=\binom n3+\left(\frac12+o(1)\right)n^{8/3},
\end{equation}
since $n^{-1/3}\binom n3=(1/6+o(1))n^{8/3}$.

For a fixed $n$-vertex $r$-uniform hypergraph $H$ with at least one edge, and hence $n\ge r$, let $\ex(n,H)$ be the maximum size of an $n$-vertex $r$-uniform hypergraph containing no copy of $H$. Such a hypergraph is called \emph{$H$-free}. If $\beta_n(H)$ is the least size of an $n$-vertex $r$-uniform hypergraph that does not pack with $H$, then
\begin{equation}\label{eq:intro-duality}
 \beta_n(H)=\binom nr-\ex(n,H).
\end{equation}
Indeed, $H,G$ do not pack exactly when $\overline G$ is $H$-free. Maximizing $e(\overline G)$ proves the identity. Unlike $\Pi_3(n)$, this ordinary Tur\'an formulation permits exceptional pairs.

\paragraph{Outline of the proof.}
The first step is structural. For a vertex $v$ of a triple system $H$, its \emph{link} $L_H(v)$ is the graph on $V(H)\setminus\{v\}$ with edge set $\{xy:vxy\in E(H)\}$. In Section~\ref{sec:structure}, we show that every nonexceptional nonpacking pair with product $(1+o(1))\binom n3$ has the form $H=S_{ab}\cup\mathcal Q$, where $e(\mathcal Q)=o(n)$. The local lemma for random injections~\cite{LS} first gives a vertex incident with a positive proportion of the edges. We then apply a common-edge count to the links and show that their possible star and matching structures force the full pair-star.

We next map $ab$ to an uncovered pair of $G$. The additional triples containing $a$ or $b$ define two graphs on the remaining vertices, while the triples avoiding both centres form a separate triple system. Section~\ref{sec:repair} gives preliminary bounds on their sizes. In Section~\ref{sec:matching-budget}, we prove a sharp two-colour graph packing theorem using the Tutte--Berge formula, edge-colouring, and short augmenting paths. A random-set alteration in Section~\ref{sec:sharp-mixed} allows us to apply this theorem while retaining all the additional triples. The resulting inequality yields the coefficient $3$ and the extremal consequences in Section~\ref{sec:classification}. Finally, the construction in Section~\ref{sec:construction} uses a Bose triple system~\cite{Bose} on the indices of a vertex partition, and therefore works for every sufficiently large $n$.

\section{Preliminaries and common-edge counts}\label{sec:notation}\label{sec:collision}
We follow Bondy and Murty~\cite{BM} for graph terminology and Alon and Spencer~\cite{AS} for probabilistic terminology. We first record the matching and local-lemma results used in the proof, then establish the common-edge estimates needed for the structural reduction. We retain the notation from Section~\ref{sec:introduction}. For an ordinary graph $F$, we also write $\Delta(F)=\Delta_1(F)$ and $\delta(F)=\delta_1(F)$. For two $n$-vertex triple systems $H,G$, the scalar $\delta=e(H)e(G)/\binom n3-1$ denotes their relative product excess. We distinguish it from the graph parameter $\delta(F)$, whose argument is always shown.

For an ordinary graph $F$, $N_F(v)=\{u:uv\in E(F)\}$ denotes the neighbourhood of $v$. A complete multipartite graph has a partition into stable sets and contains every edge between different parts. For $U\subseteq V(H)$, the induced hypergraph $H[U]$ has vertex set $U$ and edge set $\{e\in E(H):e\subseteq U\}$. We put $H-U=H[V(H)\setminus U]$ and $H-v=H-\{v\}$. A \emph{spanning subhypergraph} has the same vertex set and a subset of the edges. Deleting an edge family leaves all vertices in place. In particular, for hypergraphs $H,H^{\prime}$ on the same vertex set, $H\setminus H^{\prime}$ denotes the spanning hypergraph with edge set $E(H)\setminus E(H^{\prime})$. We identify an edge family with the hypergraph on its specified ambient set. A sum $\sum_{xy}$ is over unordered vertex pairs unless otherwise stated. With the link notation above, $e(L_H(v))=d_H(v)$ and $d_{L_H(v)}(x)=d_H(vx)$. The \emph{two-shadow} $\partial_2H$ is the simple graph on $V(H)$ consisting of the vertex pairs contained in an edge of $H$. A \emph{pair-sunflower} consists of triples through one fixed vertex pair, and its other vertices are its leaves. A triple system is \emph{linear} if every vertex pair has codegree at most one. Local arguments explicitly specify abbreviations for $\binom n3$ and $\binom n2$.

Counting incidences between edges and their $i$-subsets gives, for every $r$-uniform hypergraph,
\[
 \sum_{S\in\binom{V(H)}i}d_H(S)=\binom ri e(H)\qquad(1\le i<r).
\]
For triple systems this includes $\sum_vd_H(v)=\sum_{uv}d_H(uv)=3e(H)$ and, at a fixed vertex $v$, $\sum_{u\ne v}d_H(uv)=2d_H(v)$. Each identity counts the same incidences in two ways.

For graphs $A,B$ on the same vertex set, $A\cup B$ and $A\cap B$ are simple graphs. For a statement $\mathcal A$, its indicator $\mathbf1_{\mathcal A}$ is one when it holds and zero otherwise. In $A+B$, the weight of $uv$ is $\mathbf1_{\{uv\in E(A)\}}+\mathbf1_{\{uv\in E(B)\}}$. More generally, for a graph $J$ with nonnegative edge weights $\omega$, we use
\[
 e(J)=\sum_{uv\in\binom{V(J)}2}\omega(uv),\qquad
 d_J(v)=\sum_{u\ne v}\omega(uv),\qquad
 \Delta(J)=\max_v d_J(v),
\]
with weight zero on absent pairs. For a weighted graph, its underlying simple graph has the pairs of positive weight as edges. Neighbourhoods and nonisolated vertices refer to this underlying graph. On a graph with no vertices we set the maximum degree to zero. Thus $e(A+B)=e(A)+e(B)$, whereas $e(A\cup B)$ counts each pair only once. All degree statements refer to simple graphs unless weights are explicitly specified. The set of nonisolated vertices of the union is
\[
 \Vplus(A\cup B)=\{v:d_A(v)+d_B(v)>0\}.
\]
For graphs $A,B$ on a vertex set $V$ and $J_1,J_2$ on a vertex set $W$ with $|V|=|W|$, a \emph{two-colour packing} for the displayed correspondence is a bijection $\phi:V\to W$ such that $\phi(E(A))\cap E(J_1)=\varnothing$ and $\phi(E(B))\cap E(J_2)=\varnothing$. We also allow the correspondence with $(J_2,J_1)$, but the choice is the same for every edge. Colour names indicate membership, not a proper edge-colouring.

\subsection{Matchings, deficiency, and edge-colouring}\label{sec:standard-matching}
All graphs in this subsection are finite and simple. A \emph{matching} is a set of pairwise vertex-disjoint edges. Its maximum possible size is the matching number $\nu(F)$. A vertex incident with a matching edge is \emph{covered} by that matching. A perfect matching, or \emph{$1$-factor}, covers every vertex. A maximum matching has greatest cardinality, whereas a maximal matching is maximal under inclusion. A \emph{vertex cover} is a vertex set meeting every edge. Write $\alpha(F)$ for the stability number and $\odd(F)$ for the number of components of odd order, with $\odd(F)=0$ when $F$ has no vertices. An ordinary star has one centre adjacent to $t$ other vertices and no other edges. We may retain isolated vertices in its ambient set.

A path has distinct vertices, and its length is its number of edges. An \emph{$M$-augmenting path} is a path of positive length that alternates between edges outside and inside $M$ and has both ends uncovered by $M$. Its first and last edges lie outside $M$, so its length is odd. For sets $A,B$, write $A\triangle B=(A\setminus B)\cup(B\setminus A)$ for their symmetric difference. We first recall the elementary relation between augmenting paths and maximum matchings. We then state two classical matching and edge-colouring theorems. See~\cite{BM} for further background.

\begin{lemma}[Augmenting paths~\cite{Berge57}]\label{lem:standard-berge}
A matching $M$ is maximum if and only if there is no $M$-augmenting path. If $P$ is such a path, then $M\triangle E(P)$ is a matching of size $|M|+1$.
\end{lemma}
\begin{proof}
We compare matchings by symmetric difference. Interchanging the matching and nonmatching edges of $P$ proves the second assertion. Conversely, if another matching $M'$ has more edges than $M$, every component containing an edge of $M\triangle M'$ is an alternating path or an even alternating cycle. Some path contains one more edge of $M'$ than of $M$. Its ends are uncovered by $M$, so it is $M$-augmenting.
\end{proof}

\begin{theorem}[Tutte--Berge formula~\cite{Tutte,Berge,BM}]\label{thm:standard-tutte-berge}
For every graph $F$, its \emph{deficiency} $\operatorname{def}(F)=|V(F)|-2\nu(F)$ satisfies
\begin{equation}\label{eq:tutte-berge}
 \operatorname{def}(F)=\max_{X\subseteq V(F)}\bigl(\odd(F-X)-|X|\bigr).
\end{equation}
\end{theorem}

\begin{corollary}[Odd components forced by a small matching]\label{cor:standard-odd-components}
If $F$ has order $N$ and $\nu(F)\le m$, there is $X\subseteq V(F)$ such that
\begin{equation}\label{eq:matching-deficiency-consequence}
 \odd(F-X)\ge |X|+N-2m.
\end{equation}
Moreover, $\odd(F-X)$ and $N-|X|$ have the same parity.
\end{corollary}
\begin{proof}
Choose a set attaining the maximum in~\eqref{eq:tutte-berge}. The parity assertion follows by summing the orders of the components of $F-X$.
\end{proof}

A \emph{proper edge-colouring} assigns different colours to edges with a common end. Each colour class is a matching.

\begin{theorem}[Vizing's theorem~\cite{Vizing,BM}]\label{thm:standard-vizing}
For every nonnegative integer $D$, a simple graph of maximum degree at most $D$ has a proper edge-colouring with $D+1$ colours.
\end{theorem}

\begin{corollary}[A matching lower bound]\label{cor:standard-edge-matching}
If $F$ is simple and $\Delta(F)\le d-1$ for an integer $d\ge1$, then
\begin{equation}\label{eq:matching-edge-colouring}
 \nu(F)\ge e(F)/d.
\end{equation}
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:standard-vizing} and take a largest colour class. The resulting partition has at most $d$ classes, so this matching has at least $e(F)/d$ edges.
\end{proof}

A graph is \emph{$d$-degenerate} if every nonempty induced subgraph has a vertex of degree at most $d$. The least such $d$ is the \emph{degeneracy}. Equivalently, its vertices have an ordering in which each vertex has at most $d$ earlier neighbours. Indeed, repeatedly select such a vertex and reverse the selection order. The converse follows by considering the last vertex of any induced subgraph. More generally, if vertices of degree less than $k$ are removed until a set $U$ remains, the induced graph on $U$ has minimum degree at least $k$, unless $U$ is empty. In reverse removal order, each removed vertex has fewer than $k$ earlier neighbours, counting its neighbours in $U$.

\subsection{Probability conventions and elementary counting}\label{sec:standard-probability}
All probability spaces used here are finite. We write $\Prb(\mathcal A)$ for the probability of an event, $\mathbf1_{\mathcal A}$ for its indicator, and $\E[X]$ for expectation. Conditional probabilities are used only when the conditioning event has positive probability. We use $(x)_+=\max\{x,0\}$ and the falling factorial $(x)_r=x(x-1)\cdots(x-r+1)$, with $(x)_0=1$. Thus $\E[(X)_r]$ is a factorial moment and is different from $\E[(X-1)_+]$. Binomial coefficients with a nonnegative integer upper argument are zero when the lower argument is negative or exceeds the upper argument.

The union bound $\Prb(\bigcup_i\mathcal A_i)\le\sum_i\Prb(\mathcal A_i)$ and linearity of expectation follow by summing indicators. For $X\ge0$ and $a>0$, Markov's inequality gives $\Prb(X>a)\le\E[X]/a$. We also use the Cauchy--Schwarz inequality
\[
 |\E[XY]|^2\le\E[X^2]\E[Y^2],
\]
and Jensen's inequality $\E[f(X)]\le f(\E[X])$ for concave $f$. Its finite-space form is the defining concavity inequality applied to the possible values of $X$ with their probabilities. These are the probabilistic conventions of~\cite{AS}.

\begin{lemma}[Random subsets and random bijections]\label{lem:standard-sampling}
Let $V,W$ be sets of size $N$, and let $\pi:V\to W$ be a uniformly chosen bijection. In each assertion, all displayed subset sizes are integers between zero and $N$.
\begin{enumerate}[label=(\roman*),nosep]
\item A prescribed injection on an $r$-subset of $V$ has probability $1/(N)_r$. For an $r$-set $A\subseteq V$ and an $r$-set $B\subseteq W$, $\Prb(\pi(A)=B)=1/\binom Nr$.
\item Conditional on a specified partial bijection, the remaining bijection is uniform between the unused vertex sets.
\item If $Z$ is a uniformly chosen $m$-subset of $V$ and $S\subseteq V$ has size $r\le N$, then $\Prb(S\subseteq Z)=(m)_r/(N)_r$. Consequently, for an $r$-uniform hypergraph $F$ on $V$,
\begin{equation}\label{eq:random-subset-count}
 \E[e(F[Z])]=e(F)\frac{(m)_r}{(N)_r}.
\end{equation}
For $N\ge2$, the same identity holds for total edge weight in a nonnegative weighted graph, with $r=2$.
\end{enumerate}
\end{lemma}
\begin{proof}
We count the bijections or subsets satisfying each prescribed condition. There are $N!$ bijections, of which $(N-r)!$ extend a given injection. Summing over the $r!$ bijections from $A$ to $B$ gives (i), and the same count after fixing a partial bijection gives (ii). For (iii), exactly $\binom{N-r}{m-r}$ of the $\binom Nm$ subsets contain $S$. Sum this inclusion probability over the edges, multiplying by their weights in the weighted case.
\end{proof}

Let $N\ge1$ and $0\le d,t\le N$ be integers. If $d$ of the $N$ vertices are marked, the number $Y$ of marked vertices in a uniformly chosen $t$-subset has the \emph{hypergeometric distribution}
\begin{equation}\label{eq:hypergeometric-prelim}
 \Prb(Y=j)=\frac{\binom dj\binom{N-d}{t-j}}{\binom Nt},
 \qquad \E[Y]=\frac{td}{N}.
\end{equation}
When $N\ge2$ and two distinct marked vertices are specified, the probability that both are selected is $(t)_2/(N)_2$. These assertions follow by counting the selected marked and unmarked vertices separately and then applying Lemma~\ref{lem:standard-sampling}.

For $0\le x_i\le1$, induction gives $\prod_i(1-x_i)\ge1-\sum_i x_i$. For $0\le x<1$, the power series of the logarithm gives
\begin{equation}\label{eq:log-prelim}
 |\log(1-x)+x|\le\frac{x^2}{2(1-x)}.
\end{equation}
In particular, if $\max_i x_i=o(1)$ and $\sum_i x_i^2=o(1)$, then $\prod_i(1-x_i)=\exp(-\sum_i x_i+o(1))$.

The alteration method is a standard probabilistic tool~\cite{AS}. Here an \emph{alteration} of a chosen vertex set means deleting one vertex from each edge of a specified family contained in it. The union of the selected vertices has size at most the number of those edges and meets every one of them. Thus the remaining induced hypergraph has no such edge. We apply this observation after choosing a random set with suitable edge-count bounds. The bounds need not hold independently.

All asymptotic assertions refer to sequences whose order tends to infinity. For eventually positive $g_n$, the relations $f_n=O(g_n)$ and $f_n=o(g_n)$ mean, respectively, that $|f_n|/g_n$ is bounded and tends to zero. For nonnegative quantities, $f_n=\Omega(g_n)$ means $g_n=O(f_n)$, and $f_n=\Theta(g_n)$ means both bounds hold. Constants may depend on displayed fixed parameters. A statement uniform over uncovered pairs holds for every sequence of such choices. Write $a_n\gg b_n$ if $a_n/b_n\to\infty$. Whenever we extend a random partial bijection, we choose its extension uniformly. The images of distinct vertices are not independent.

\begin{lemma}[Two prescribed edges in positive density]\label{lem:standard-two-edges}
Fix $r\in\{2,3\}$ and $c>0$. If $J$ is an $r$-uniform hypergraph on $n$ vertices with $e(J)\ge c\binom nr$, then, under a uniformly chosen bijection onto $V(J)$, the images of any two distinct prescribed $r$-sets are both edges of $J$ with probability bounded below by a positive constant, for sufficiently large $n$.
\end{lemma}
\begin{proof}
We count ordered edge pairs according to the size of their intersection. Double counting and the Cauchy--Schwarz inequality give the required lower bounds in each case.

Let $Q_j(J)$ count ordered pairs of distinct edges with intersection of size $j$. If the two prescribed sets intersect in $j$ vertices, the required probability is
\begin{equation}\label{eq:two-edge-probability}
 \frac{Q_j(J)}{\binom nr\binom rj\binom{n-r}{r-j}}.
\end{equation}
For $r=2$ and $b=e(J)=\Theta(n^2)$,
\[
 Q_1(J)=\sum_v(d_J(v))_2\ge(2b)^2/n-2b=\Omega(n^3),
 \qquad Q_0(J)=b^2-O(n^3)=\Omega(n^4).
\]
For $r=3$ and $b=\Theta(n^3)$, double counting and Cauchy--Schwarz give
\begin{align*}
 Q_2(J)&=\sum_{uv}(d_J(uv))_2
       \ge\frac{(3b)^2}{\binom n2}-3b=\Omega(n^4),\\
 Q_1(J)&=\sum_v(d_J(v))_2-2Q_2(J)=\Omega(n^5),\\
 Q_0(J)&=b(b-1)-Q_1(J)-Q_2(J)=\Omega(n^6).
\end{align*}
Here $Q_2(J)=O(n^4)$ and $Q_1(J)=O(n^5)$ by counting all possible intersecting edge pairs. Substitution into~\eqref{eq:two-edge-probability} proves the lemma.
\end{proof}

\subsection{The local lemma for random bijections}\label{sec:standard-local-lemma}
For events $(\mathcal A_i)_{i\in I}$, a graph $\mathcal D$ on $I$ is a \emph{negative-dependency graph} if, for every $i$ and every
$S\subseteq I\setminus(\{i\}\cup N_{\mathcal D}(i))$,
\begin{equation}\label{eq:negative-dependency-definition}
 \Prb\left(\mathcal A_i\,\middle|\,
       \bigcap_{j\in S}\overline{\mathcal A_j}\right)
 \le\Prb(\mathcal A_i)
\end{equation}
whenever the conditioning event has positive probability. The bar denotes the complement of an event. This is not a claim of mutual independence.

\begin{samepage}
Erd\H{o}s and Spencer~\cite{ES} established a lopsided form of the local lemma. We use the following asymmetric product form, recorded in~\cite[Lemma~3]{LS}. See also~\cite{AS}.
\begin{lemma}[Lopsided Lov\'asz Local Lemma, product form]\label{lem:standard-lopsided}
Suppose $\mathcal D$ is a negative-dependency graph for finitely many events $(\mathcal A_i)_{i\in I}$. If numbers $x_i\in[0,1)$ satisfy
\begin{equation}\label{eq:lopsided-hypothesis}
 \Prb(\mathcal A_i)\le x_i\prod_{j\in N_{\mathcal D}(i)}(1-x_j)
 \qquad(i\in I),
\end{equation}
then
\begin{equation}\label{eq:lopsided-product}
 \Prb\left(\bigcap_{i\in I}\overline{\mathcal A_i}\right)
 \ge\prod_{i\in I}(1-x_i)>0.
\end{equation}
\end{lemma}
\end{samepage}

\begin{lemma}[A dependency graph for prescribed bijections]\label{lem:standard-injection}
Let $\pi:V\to W$ be uniform over bijections between two $N$-sets. For each $i\in I$, prescribe a bijection $\psi_i:S_i\to T_i$, where $S_i\subseteq V$ and $T_i\subseteq W$, and let $\mathcal A_i=\{\pi:\pi|_{S_i}=\psi_i\}$.
Join distinct $i,j$ whenever $S_i\cap S_j\ne\varnothing$ or $T_i\cap T_j\ne\varnothing$. The resulting graph is a negative-dependency graph.
\end{lemma}
This is the form of~\cite[Theorem~1]{LS} obtained by joining all events whose prescribed domains or images intersect. Its graph contains the conflict graph of the prescribed bijections. Adding edges preserves negative dependency, since it restricts the collections of nonneighbours in~\eqref{eq:negative-dependency-definition}.

\subsection{The expected number of additional common edges}
For a uniformly random bijection $\pi:V(H)\to V(G)$, let $X=|\pi(E(H))\cap E(G)|$. If $H,G$ do not pack, the expectation bound~\eqref{eq:intro-basic} gives $\delta\ge0$, and
\begin{equation}\label{eq:excess}
 X\ge1,\qquad \E[(X-1)_+]=\delta,\qquad \Prb(X\ge2)\le\delta.
\end{equation}
Any count $Y\le X$ obtained by retaining an edge subfamily satisfies $\E[(Y-1)_+]\le\delta$. The retained subfamily need not itself form a nonpacking pair with the other hypergraph.
\subsection{The probability of no common edge}
The next estimate applies the random-injection framework of Lu and Sz\'ekely~\cite{LS}. We give the details to make the dependence on the maximum degrees explicit.
\begin{lemma}[Probability of no common edge]\label{lem:void}
Fix $r\ge2$. Let $F_n,J_n$ be nonempty $r$-uniform hypergraphs on $n$ vertices, with
\[
 \lambda_n=\frac{e(F_n)e(J_n)}{\binom{n}{r}}=O(1),\qquad
 \frac{\Del(F_n)}{e(F_n)}+
 \frac{\Del(J_n)}{e(J_n)}=o(1).
\]
If $Y_n$ counts their common edges under a uniformly chosen vertex bijection, then
\[
 \Prb(Y_n=0)\ge \exp(-\lambda_n-o(1)).
\]
Hence, if $\lambda_n\to\lambda>0$, then
\[
 \liminf\E[(Y_n-1)_+]\ge \lambda-1+e^{-\lambda}>0.
\]
\end{lemma}
\begin{proof}
We apply the lopsided local lemma to events that prescribe the image of a single edge. The degree assumptions make the total probability of neighbouring events negligible, which gives the required product estimate.

Choose a uniformly random bijection $\pi:V(F_n)\to V(J_n)$. For $A\in E(F_n)$, $B\in E(J_n)$ and a bijection $\psi:A\to B$, let $\mathcal A_{A,B,\psi}=\{\pi:\pi|_A=\psi\}$.
These are the prescribed-bijection events of Lemma~\ref{lem:standard-injection}. By Lemma~\ref{lem:standard-sampling}, each has probability $p_n=1/(n)_r$, and the sum of their probabilities is $r!e(F_n)e(J_n)/(n)_r=\lambda_n$. Their simultaneous avoidance is exactly the event $Y_n=0$.

Index the events by a finite set $I$ and join two indices whenever their prescribed domains or images intersect. This is a negative-dependency graph by Lemma~\ref{lem:standard-injection}.

For every index $i$, the sum of probabilities of its neighbouring events is at most
\[
 r\lambda_n\left(
 \frac{\Del(F_n)}{e(F_n)}+
 \frac{\Del(J_n)}{e(J_n)}\right)=:\eta_n=o(1).
\]
Put $x_n=(1+4\eta_n)p_n$. For sufficiently large $n$, $\eta_n\le1/4$, $0\le x_n<1$, and
\[
 x_n\prod_{j\sim i}(1-x_n)
 \ge (1+4\eta_n)p_n\bigl[1-(1+4\eta_n)\eta_n\bigr]\ge p_n.
\]
Lemma~\ref{lem:standard-lopsided} therefore gives
\[
 \Prb(Y_n=0)\ge\prod_{i\in I}(1-x_n)=\exp(-\lambda_n-o(1)).
\]
Indeed, $\sum_{i\in I}x_n=(1+4\eta_n)\lambda_n=\lambda_n+o(1)$ and $\sum_{i\in I}x_n^2=o(1)$, so~\eqref{eq:log-prelim} applies. Finally,
$\E[(Y-1)_+]=\E[Y]-1+\Prb(Y=0)$ for every nonnegative integer-valued $Y$.
\end{proof}

\begin{corollary}[Concentration from negligible excess]\label{cor:heavy}
Let $F_n,J_n$ be nonempty $r$-uniform hypergraphs on $n$ vertices, where $r\ge2$ is fixed, and let $Y_n$ count their common edges under a uniformly random bijection. If
\[
 \frac{e(F_n)e(J_n)}{\binom nr}\longrightarrow\lambda>0,
 \qquad \E[(Y_n-1)_+]\longrightarrow0,
\]
then
\[
 \liminf_{n\to\infty}\left(
 \frac{\Del(F_n)}{e(F_n)}+\frac{\Del(J_n)}{e(J_n)}\right)>0.
\]
In particular, if the second ratio tends to zero, there is a constant $a>0$ such that, for all sufficiently large $n$, some vertex of $F_n$ is incident with at least $a e(F_n)$ edges.
\end{corollary}
\begin{proof}
We argue by contradiction. A zero lower limit would give a subsequence on which both ratios tend to zero. Lemma~\ref{lem:void} would then imply
$\liminf\E[(Y_n-1)_+]\ge\lambda-1+e^{-\lambda}>0$, a contradiction. The final assertion follows by taking a vertex of maximum degree.
\end{proof}

Only the probability of no common edge is needed below. The estimate does not require Poisson convergence.

\subsection{Common-edge counts for ordinary graphs}
\begin{lemma}[Graphs with negligible expected excess]\label{lem:graph}
Let $F_n,J_n$ be graphs on $n$ vertices, and let $Z_n$ count their common edges under a uniformly chosen vertex bijection. Suppose
\[
 \frac{e(F_n)e(J_n)}{\binom{n}{2}}\longrightarrow\lambda>0,
 \qquad \E[(Z_n-1)_+]\longrightarrow0.
\]
After passing to a subsequence and interchanging $F_n,J_n$, one of the following holds:
\begin{enumerate}[label=(\roman*),nosep]
\item $F_n$ has exactly one edge for all sufficiently large $n$.
\item $e(F_n),e(J_n)=\Theta(n)$, there are vertices $u_n\in V(F_n)$ with $e(F_n-u_n)=o(n)$, and $J_n$ can be made a matching by deleting $o(n)$ edges.
\end{enumerate}
\end{lemma}
\begin{proof}
After treating bounded edge counts, we find a vertex incident with a positive proportion of the edges and show that its degree is linear in $n$. A hypergeometric count then makes the other graph close to a matching. Finally, factorial moments force almost all edges of the first graph to meet the chosen vertex.

The identity $\E[Z_n]=\Prb(Z_n>0)+\E[(Z_n-1)_+]$ gives $\lambda\le1$. If one edge count is bounded, take a subsequence on which it is constant. The other graph then has positive edge density. Unless the bounded count is one, Lemma~\ref{lem:standard-two-edges} makes two fixed edges common with probability bounded away from zero, contradicting the expected-excess hypothesis.

We may therefore suppose both edge counts tend to infinity. By Corollary~\ref{cor:heavy}, one graph, say $F_n$, contains a star with centre $u$ and size $t\ge a e(F_n)$, for a fixed $a>0$. Denote by $W$ the number of common edges of this star with $J_n$. Its mean is bounded above and below by positive constants, and $\E[(W-1)_+]=o(1)$.

We claim that $t=\Theta(n)$. Otherwise take a subsequence with $t=o(n)$. In that case $t\to\infty$. Put $N=n-1$ and let $r_x=d_{J_n}(x)$. Given the image $x$ of the star centre,
\[
 \Prb(W>0\mid\pi(u)=x)=f_t(r_x),\qquad
 f_t(r)=1-\frac{\binom{N-r}{t}}{\binom{N}{t}}.
\]
Extend $f_t$ linearly on $[0,N]$ between consecutive integers. For integers $0\le r<N$, its successive differences are
\[
 f_t(r+1)-f_t(r)=\frac{\binom{N-r-1}{t-1}}{\binom Nt},
\]
which are nonincreasing in $r$. Thus $f_t$ is concave, and Jensen's inequality implies
\[
 \Prb(W>0)\le f_t(\bar r),\qquad
 \bar r=2e(J_n)/n.
\]
Taking a further subsequence, write $t\bar r/N\to\lambda_*>0$. Then $\bar r\to\infty$ and $\bar r/N\to0$. Put $r_0=\lfloor\bar r\rfloor$. Since $r_0+t=o(N)$, all factors in the following ratio are positive for sufficiently large $N$. Applying~\eqref{eq:log-prelim} to its product of $t$ factors gives
\[
 \begin{aligned}
 \log\frac{\binom{N-r_0}{t}}{\binom Nt}
 &=-\frac{tr_0}{N}
   +O\!\left(\frac{t^2r_0+tr_0^2}{N^2}\right)\\
 &=-\frac{t\bar r}{N}+O(t/N+1/t)\longrightarrow-\lambda_*.
 \end{aligned}
\]
The error estimate uses only that $t\bar r/N$ remains bounded. It requires no rate of convergence for this mean. Linear interpolation changes $f_t$ by at most $t/N=o(1)$. Hence $f_t(\bar r)\to1-e^{-\lambda_*}$. Therefore
\[
 \liminf\E[(W-1)_+]\ge\lambda_*-1+e^{-\lambda_*}>0,
\]
a contradiction. Thus $t=\Theta(n)$, and both graphs have $\Theta(n)$ edges.

Pair up the $r_x$ neighbours of $x$ arbitrarily. The number of neighbour-pairs both hit by the $t$ leaves is at most $(W-1)_+$. Consequently
\[
 \E[(W-1)_+\mid\pi(u)=x]
 \ge \left\lfloor\frac{r_x}{2}\right\rfloor
 \frac{t(t-1)}{(n-1)(n-2)}.
\]
Averaging gives $\sum_x(r_x-1)_+=o(n)$. Whenever a vertex has degree at least two, deleting one of its incident edges reduces this nonnegative integer sum by at least one. Thus at most $o(n)$ deletions give a matching $M_n$. Its size is still $\Theta(n)$.

Use the same uniformly random vertex bijection as for $Z_n$, and let $V$ count the common edges with the spanning matching $M_n\subseteq J_n$. Then $V\le Z_n$, so $\E[(V-1)_+]\le\E[(Z_n-1)_+]=o(1)$. Only tuples of pairwise disjoint edges of $F_n$ contribute to its factorial moments. Lemma~\ref{lem:standard-sampling} gives, for $j=2,3$,
\[
 \E[(V)_j]\le
 \frac{2^j(e(F_n))_j(e(M_n))_j}{(n)_{2j}}=O(1).
\]
By the Cauchy--Schwarz inequality,
\[
 \bigl(\E[(V)_2]\bigr)^2
 \le \E[(V-1)_+]\,\E[V^2(V-1)]
 =\E[(V-1)_+]\bigl(\E[(V)_3]+2\E[(V)_2]\bigr)=o(1).
\]
Thus $\E[(V)_2]=o(1)$. Writing $r=e(F_n-u)$, there are at least $2r(t-2)$ ordered pairs consisting of one edge through $u$ and one disjoint edge of $F_n-u$. Consequently,
\[
 \E[(V)_2]\ge
 \frac{2r(t-2)(e(M_n))_2}{\binom n2\binom{n-2}2}.
\]
Since $t,e(M_n)=\Theta(n)$, the right side is at least a positive constant times $r/n$. Hence $r=o(n)$, proving (ii).
\end{proof}

\section{Structural reduction}\label{sec:structure}
\begin{theorem}[Near-critical structure]\label{thm:structure}
Let $H_n,G_n$ be nonexceptional nonpacking triple systems, both of order $n$, satisfying
\[
 e(H_n)e(G_n)=(1+o(1))\binom{n}{3}.
\]
For all sufficiently large $n$, after interchanging the sides when necessary, there are pairs $a_nb_n$ such that
\begin{gather*}
 S_{a_nb_n}\subseteq H_n,\qquad e(H_n\setminus S_{a_nb_n})=o(n),\\
 e(G_n)=\tfrac13\binom{n}{2}+o(n^2),\qquad
 \sum_{xy\in\binom{V(G_n)}2}|d_{G_n}(xy)-1|=o(n^2).
\end{gather*}
In particular, $G_n$ has an uncovered pair.
\end{theorem}
The last conclusion says that almost every vertex pair of $G_n$ has codegree one and that the total excess codegree is $o(n^2)$. It does not specify a Steiner triple system close to $G_n$. We first prove three lemmas about links and pair-sunflowers. Throughout these lemmas, $H$ and $G$ belong to sequences whose common order $n$ tends to infinity.

\subsection{Links and pair-sunflowers}
\begin{lemma}[Incompatible link-star centres]\label{lem:centres}
For every triple system $G$ on $n\ge3$ vertices,
\[
 \sum_{v\in V(G)}\left(d_G(v)-\max_{u\ne v}d_G(uv)\right)
 \ge e(G)-n.
\]
\end{lemma}
\begin{proof}
We choose a preferred neighbour at each vertex from a largest link-star. At most $n$ triples contain the preferred neighbour of each of their vertices, and every other edge contributes to the required sum.

For each $v$, choose $c(v)\ne v$ so that $d_G(vc(v))$ is as large as possible. Call a triple $A$ closed if $c(v)\in A$ for every $v\in A$. In the digraph with arcs $v c(v)$, every vertex has outdegree one and there are no loops. A closed triple induces either a directed $3$-cycle, or a directed $2$-cycle together with a third vertex whose successor belongs to that cycle. There are at most $n$ closed triples: every vertex outside a directed cycle belongs to at most one triple of the second kind, and distinct directed cycles are disjoint.

Every edge that is not closed contributes at least one to the sum on the left. The assertion follows.
\end{proof}

For a triple system $G$, put $\sigma(G)=\sum_{xy}(d_G(xy)-1)_+$ and $z(G)=|\{xy\in\tbinom{V(G)}2:d_G(xy)=0\}|$.
The \emph{uncovered-pair graph} has vertex set $V(G)$ and edge set $\{xy\in\binom{V(G)}2:d_G(xy)=0\}$, so its size is $z(G)$. Thus
\begin{equation}\label{eq:surplus}
 3e(G)=\binom{n}{2}-z(G)+\sigma(G).
\end{equation}

\begin{lemma}[A sunflower with linearly many edges forces small pair surplus]\label{lem:surplus}
Suppose $H,G$ are nonpacking triple systems on $n$ vertices at product $(1+\delta)\binom{n}{3}$, and $d_H(ab)\ge a_0 n$ for a fixed $a_0>0$. Then
\[
 \sigma(G)=O_{a_0}(\delta n^2).
\]
\end{lemma}
\begin{proof}
We retain the sunflower and condition on the image of its centre pair. Pairing the possible completions bounds the expected number of additional common edges from below by the total excess codegree of $G$.

Retain only the $u=d_H(ab)$ edges through $ab$, and let $Y$ be their number of common edges. Given $\pi(ab)=xy$, $Y$ has a hypergeometric distribution obtained by selecting $u$ of the $n-2$ possible completions of $xy$. Pair up the $d_G(xy)$ forbidden completions. As in Lemma~\ref{lem:graph},
\[
 \E[(Y-1)_+\mid\pi(ab)=xy]
 \ge \frac{u(u-1)}{2(n-2)(n-3)}(d_G(xy)-1)_+.
\]
Average over $xy$ and use $\E[(Y-1)_+]\le\delta$.
\end{proof}

\begin{lemma}[Two distinct sunflowers with linearly many edges cannot coexist]\label{lem:two-pairs}
Fix $a_0>0$. Let $H,G$ be triple systems on $n$ vertices, with $e(G)=\Theta(n^2)$, $\Del(G)=o(n^2)$, and $\sigma(G)=o(n^2)$. If $H$ contains two distinct pairs $P,Q$ with $d_H(P),d_H(Q)\ge a_0n$, then its number of common edges with $G$ under a uniformly chosen bijection satisfies
\[
 \Prb(X\ge2)\ge c_0+o(1)
\]
for some $c_0>0$ depending only on $a_0$ and the lower bound for $e(G)/n^2$.
\end{lemma}
\begin{proof}
We show that the two centre pairs have a positive probability of mapping to covered pairs with distinct, unique completions. Conditional on these images, a direct count places both completing vertices among the required leaves.

Let $S=\partial_2G$ be the graph of covered pairs of $G$. By~\eqref{eq:surplus},
\[
 e(S)=3e(G)-\sigma(G)=\Theta(n^2).
\]
Write $p=e(S)/\binom{n}{2}$, bounded away from zero. For two random pairs with the fixed intersection pattern of $P,Q$, the probability that both lie in $S$ is at least $p^2-o(1)$. For adjacent pairs this follows from $\sum_vd_S(v)^2\ge(2e(S))^2/n$. For disjoint pairs it follows by removing $O(n^3)$ intersecting ordered edge-pairs from $e(S)^2$.

Only $o(n^2)$ vertex pairs have codegree greater than one. We next exclude the event that two covered image pairs have the same completing vertex, or that a completing vertex lies in the image of $P\cup Q$. For adjacent image pairs, the expected number of common completing vertices is at most
\[
 \frac{2\sum_{xy}d_G(xy)(d_G(xy)-1)}{(n)_3}
 \le O\!\left(\frac{\sigma(G)}{n^2}\right)=o(1).
\]
For disjoint image pairs it is at most
\[
 \frac{4\sum_vd_G(v)^2}{(n)_4}=o(1).
\]
If a completing vertex belongs to $\pi(P\cup Q)$, then some three-element subset of this set is an edge of $G$. Since $|P\cup Q|\le4$, the union bound and Lemma~\ref{lem:standard-sampling} bound this probability by
\[
 \binom{|P\cup Q|}{3}\frac{e(G)}{\binom n3}
 \le \frac{4e(G)}{\binom n3}=O(n^{-1}).
\]

The two image pairs therefore have codegree one and distinct completing vertices outside their union with probability at least $p^2-o(1)$. Condition on a restriction $\pi|_{P\cup Q}$ with these properties. The two completing vertices are then fixed, and their inverse images form a uniformly chosen ordered pair of distinct vertices outside $P\cup Q$. Let $L_P,L_Q$ be the respective leaf sets after removing $P\cup Q$, and put $b_0=|P\cup Q|$. Both leaf sets have size at least $a_0n-O(1)$. The conditional probability of the two required memberships is exactly
\[
 \frac{|L_P||L_Q|-|L_P\cap L_Q|}{(n-b_0)_2}
 \ge a_0^2-o(1).
\]
This calculation permits the leaf sets to overlap. The resulting common edges are distinct, since each uses a completing vertex outside $\pi(P\cup Q)$. Combining this estimate with the probability $p^2-o(1)$ of the conditioning event proves the assertion.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:structure}}
\begin{proof}
We first use a vertex of large degree to control the degree sequence of the other hypergraph. The link classification then leaves three possibilities. Two give the exceptional families, while the third gives an almost full pair-star. A final conditional expectation argument shows that this pair-star is full.

Write $m=e(H)$, $b=e(G)$, and $mb=(1+\delta)\binom n3$, where $\delta\to0$. We argue along subsequences.

\paragraph{A vertex of large degree.}
By Corollary~\ref{cor:heavy}, interchange the sides and pass to a subsequence so that some $v\in V(H)$ has
\[
 d_H(v)=\alpha m,\qquad \alpha\ge a_0>0.
\]
For $w\in V(G)$, put $y_w=d_G(w)/b$. We separate the edges containing $v$ from those avoiding $v$. Conditional on $\pi(v)=w$, their images are uniform among the corresponding triples containing or avoiding $w$. Thus, for sufficiently large $n$,
\[
 \begin{aligned}
 \E[X\mid\pi(v)=w]
 &=\frac{d_H(v)d_G(w)}{\binom{n-1}{2}}
   +\frac{(m-d_H(v))(b-d_G(w))}{\binom{n-1}{3}}\\
 &=(1+\delta)\left[\frac{\alpha n y_w}{3}
       +\frac{(1-\alpha)n(1-y_w)}{n-3}\right]\ge1.
 \end{aligned}
\]
The bracket equals one at $y_w=3/n$ and has slope
$n(n\alpha-3)/(3(n-3))$. The conditional inequality yields the pointwise bound
\[
 y_w\ge \frac3n-\frac{3(n-3)\delta}{n(n\alpha-3)(1+\delta)}
 >0
\]
for all sufficiently large $n$. Thus $G$ has no isolated vertices. Since $\sum_wy_w=3$, summing the deficits below $3/n$ also gives
\begin{equation}\label{eq:flat}
 \sum_w\left|d_G(w)-\frac{3b}{n}\right|=O_{a_0}(\delta b).
\end{equation}
In particular, $\Del(G)\le3b/n+O_{a_0}(\delta b)=o(b)$. Moreover, every set $T$ of $o(n)$ vertices satisfies $\sum_{w\in T}d_G(w)=o(b)$.

Put $F=L_H(v)$ and $h_w=\E[(X-1)_+\mid\pi(v)=w]$. The law of total expectation gives $\sum_wh_w=n\delta$. Let $\zeta_n=\sqrt\delta+n^{-1}$ and define
\[
 \mathcal T_n=\left\{w:\left|d_G(w)-\frac{3b}{n}\right|
          \le\frac{\zeta_n b}{n},\quad h_w\le\zeta_n\right\}.
\]
By~\eqref{eq:flat} and the preceding sum,
\[
 |V(G)\setminus\mathcal T_n|
 \le O_{a_0}\!\left(\frac{\delta n}{\zeta_n}\right)=o(n).
\]
For $w\in\mathcal T_n$, let $J_w=L_G(w)$ and let $Z_w$ count the common edges of $F,J_w$ under the conditional random bijection. Then, uniformly on $\mathcal T_n$,
\[
 e(J_w)=(1+o(1))\frac{3b}{n},\qquad
 \frac{e(F)e(J_w)}{\binom{n-1}{2}}=\alpha+o(1),\qquad
 \E[(Z_w-1)_+]\le h_w\le\zeta_n=o(1).
\]
Pass to a subsequence on which $\alpha$ converges. Lemma~\ref{lem:graph} applies to every sequence of choices $w\in\mathcal T_n$. Its applicable conclusions are uniform: any failure with a fixed positive error would select a contrary sequence of such choices. The graph $F$ does not depend on $w$. A graph with $\Theta(n)$ edges cannot become both a star and a matching by deleting $o(n)$ edges, since a star and a matching have at most one common edge. We consider the resulting alternatives in turn.

\paragraph{A hypergraph of bounded size.}
If $e(F)=1$, then $m=O(1)$ and $b=\Theta(n^3)$. If $H$ had two edges, Lemma~\ref{lem:standard-two-edges}, with $r=3$, would give a positive probability that both have their images in $G$, contrary to~\eqref{eq:excess}. Hence $m=1$, and nonpacking forces $G$ to be complete. This pair is exceptional.

\paragraph{Links with one edge.}
If the typical graph $J_w$ has one edge, then~\eqref{eq:flat} implies
\[
 b=(1+o(1))n/3,\quad m=(1+o(1))\binom{n-1}{2},\quad
 \sum_w|d_G(w)-1|=o(n).
\]
Thus $G$ contains a matching covering $n-o(n)$ vertices.

In fact, all but $o(n)$ vertices of degree one lie in components consisting of a single edge. The number of edges incident with a vertex of degree at least two is at most $2\sum_w(d_G(w)-1)_+=o(n)$. We claim that $e(H-v)=o(n^2)$. Otherwise, on a subsequence, $H-v$ contains a positive proportion of the edges of $H$. For the following random bijection, regard its edge set as a spanning subhypergraph of $H$, with $v$ isolated. The expected excess of its common-edge count is still $o(1)$, and $\Delta_1(G)/e(G)=o(1)$. Corollary~\ref{cor:heavy} yields a vertex $u\ne v$ incident with $\Theta(n^2)$ edges of $H-v$. A uniformly chosen bijection sends $u,v$ to vertices in different edges of the almost-spanning matching with probability $1-o(1)$. Conditional on these images, the inverse images of the other two vertices in each of the two matching edges form a uniformly chosen ordered quadruple of distinct vertices. Restrict the link at $v$ to vertices outside $\{u,v\}$ and the link at $u$ in $H-v$ to the same set. This removes at most $O(n)$ edges from either link. Both still have size $\Theta(n^2)$. Only $O(n^3)$ ordered pairs of their edges intersect, whereas their size product is $\Theta(n^4)$. Thus both corresponding pairs belong to these links with probability bounded away from zero. This contradicts~\eqref{eq:excess}.

It follows that $H$ differs from the full vertex-star at $v$ by $o(n^2)$ edges. We now show that every edge of this star is present. If $vab$ were absent, choose an edge $xyz\in E(G)$ all of whose vertices have degree one. Such an edge exists because only $o(n)$ edges of $G$ are incident with a vertex of degree other than one. Fix $v\mapsto x$, $a\mapsto y$, and $b\mapsto z$. No present star edge has an image in $E(G)$. The same holds for every additional edge containing $a$ or $b$. Each remaining additional edge has conditional probability $O(n^{-2})$ of having its image in $E(G)$. There are $o(n^2)$ such edges. The union bound therefore gives an extension with no common edge, a contradiction. Thus $H$ contains the full vertex-star. Since $G$ has no isolated vertices, the pair is exceptional.

\paragraph{Links with linearly many edges.}
In the remaining alternative, both link graphs have linearly many edges, so
\[
 m=\Theta(n),\qquad b=\Theta(n^2).
\]
If $F$ can be made a matching by deleting $o(n)$ edges, then $e(J_w)-\Delta(J_w)=o(n)$ uniformly on $\mathcal T_n$, by the sequential form of Lemma~\ref{lem:graph}. By~\eqref{eq:flat}, the total degree on the $o(n)$ vertices outside $\mathcal T_n$ is $o(n^2)$. Therefore
\[
 \sum_w\left(d_G(w)-\max_{z\in V(G)\setminus\{w\}}d_G(wz)\right)=o(n^2),
\]
contradicting Lemma~\ref{lem:centres}, since $b=\Theta(n^2)$.

Therefore $e(F)-\Delta(F)=o(n)$, yielding a pair $ab\in\binom{V(H)}2$ with $d_H(ab)=\Theta(n)$. By Lemma~\ref{lem:surplus}, $\sigma(G)=o(n^2)$.

We next show that almost all edges of $H$ contain $ab$. Let $R$ be the spanning subhypergraph consisting of the edges not containing $ab$. Suppose, on a further subsequence, that $e(R)\ge c n$ for a fixed $c>0$. Its common-edge count is at most $X$. Since $e(R)e(G)/\binom n3$ is bounded above and below by positive constants and $\Delta_1(G)/e(G)=o(1)$, Corollary~\ref{cor:heavy}, after a further subsequence if necessary, gives $u\in V(H)$ with $d_R(u)=\Theta(n)$.

For $w\in V(G)$, let $Z^R_w$ be the common-edge count of $L_R(u)$ and $L_G(w)$ conditional on $\pi(u)=w$, and put $r_w=\sum_{z\ne w}(d_G(wz)-1)_+$.
Each link $L_G(w)$ can be made a matching by deleting at most $r_w$ edges. Moreover,
\[
 \sum_w r_w=2\sigma(G)=o(n^2),\qquad
 \frac1n\sum_w\E[(Z^R_w-1)_+]\le\delta=o(1).
\]
Together with~\eqref{eq:flat}, these estimates give a set of $n-o(n)$ vertices on which $e(L_G(w))=\Theta(n)$, $r_w=o(n)$, and $\E[(Z^R_w-1)_+]=o(1)$ hold uniformly. Select such a vertex at each order and pass to a subsequence on which the positive common-edge means converge. Lemma~\ref{lem:graph} implies that $e(L_R(u))-\Delta(L_R(u))=o(n)$: its opposite conclusion would make the same linear-size link of $G$ both a star and a matching after deleting $o(n)$ edges. Thus $R$ contains a pair of codegree $\Theta(n)$. This pair differs from $ab$, since $d_R(ab)=0$, contradicting Lemma~\ref{lem:two-pairs}. Hence
\begin{equation}\label{eq:almost-pair}
 e(H)-d_H(ab)=o(n).
\end{equation}
Since $d_H(ab)\le n-2$, we have $m\le n+o(n)$. On the other hand, $3b\le\binom{n}{2}+\sigma(G)$, so the product assumption implies $m\ge n-o(n)$. It follows that
\[
 m=n-2+o(n),\quad d_H(ab)=n-2-o(n),\quad
 b=\tfrac13\binom{n}{2}+o(n^2),\quad z(G)+\sigma(G)=o(n^2).
\]

\paragraph{Completion of the pair-star.}
We first choose an edge $xyz\in E(G)$ whose three pairs have codegree one and whose three vertices have degree at most $2n$. Indeed, at most $2\sigma(G)=o(n^2)$ edges contain a pair of codegree at least two. Also $3b/n<n$ for sufficiently large $n$, and hence
\[
 \sum_{w:d_G(w)>2n}d_G(w)
 \le2\sum_w|d_G(w)-3b/n|=o(n^2).
\]
Thus only $o(n^2)$ edges meet these vertices, while $b=(1/6+o(1))n^2$.

If an edge $abu_0$ of the full pair-star were absent from $H$, fix $a\mapsto x$, $b\mapsto y$, and $u_0\mapsto z$. No present edge through $ab$ has an image in $E(G)$, because $z$ is the unique vertex completing $xy$ to an edge. An additional edge meeting $\{a,b,u_0\}$ in two vertices contains $a,u_0$ or $b,u_0$. Its image also avoids $G$, since $xz$ and $yz$ have unique completions. If it meets this set in exactly one vertex, its conditional probability of having its image in $E(G)$ is at most
\[
 \frac{\max\{d_G(x),d_G(y),d_G(z)\}}{\binom{n-3}2}
 \le\frac{2n}{\binom{n-3}2}=O(n^{-1}).
\]
If it is disjoint from the set, that probability is at most $b/\binom{n-3}3=O(n^{-1})$. There is no additional edge equal to the prescribed triple. The $o(n)$ additional edges in~\eqref{eq:almost-pair} therefore have total conditional probability $o(1)$ of producing a common edge. The union bound gives a packing, a contradiction. Hence $S_{ab}\subseteq H$.

Every other subsequential alternative gives an exceptional pair. Thus every nonexceptional sequence has the asserted pair-star structure. Finally, $G$ has an uncovered pair, since otherwise $S_{ab}\subseteq H$ would make the pair exceptional.
\end{proof}

\section{Preliminary bounds for pair-star extensions}\label{sec:repair}
\subsection{An induced-subgraph estimate}\label{sec:peeling}
\begin{samepage}
\begin{lemma}[An induced subgraph with controlled maximum degree]\label{lem:peeling}
Let $J$ be a graph on $Q\ge2$ vertices with nonnegative edge weights and total edge weight at most $j\ge0$, and let $\eps>0$. Put
\[
 p=\frac{2j}{Q(Q-1)}.
\]
There is a vertex set $W$, of size $w$, such that
\begin{equation}\label{eq:peeling}
 w(w-1)\ge\frac{\eps}{1+\eps}Q(Q-1),\qquad
 \Delta(J[W])\le(1+\eps)p(w-1).
\end{equation}
If $j=0$, take $W=V(J)$.
\end{lemma}
\end{samepage}
\begin{proof}
We delete vertices whose weighted degree exceeds the stated bound. Counting each edge weight at its first deletion shows that this cannot remove too many vertices.

If $j=0$, every edge has weight zero and the conclusion holds with $W=V(J)$. Assume $j>0$. Successively delete a vertex of degree greater than $(1+\eps)p(k-1)$ whenever the remaining induced subgraph has order $k$ and such a vertex exists. Let $W$ be the remaining vertex set and put $w=|W|$. Every edge weight is counted only when its first endpoint is deleted. Consequently,
\[
 (1+\eps)p\left(\binom{Q}{2}-\binom w2\right)\le j=p\binom{Q}{2}.
\]
Rearranging gives the first inequality. Every remaining vertex satisfies the stated degree bound, which proves the second inequality. In particular, $w=\Omega_\eps(Q)$.
\end{proof}

Bollob\'as, Kostochka and Nakprasit~\cite{BKN} studied graph packing under maximum-degree and degeneracy conditions. We use the following elementary estimate in terms of edge counts.

\begin{proposition}[A bound for nonpacking graphs]\label{thm:blocker}
Let $F_Q,J_Q$ be nonpacking graphs on $Q$ vertices, with $0<f=e(F_Q)=o(Q)$, and let $d$ be the degeneracy of $F_Q$. Writing $j=e(J_Q)$, we have
\begin{equation}\label{eq:graphdeg}
 jd\ge(1-o(1))\frac{Q^2}{2},\qquad
 j\sqrt f\ge\left(\frac1{2\sqrt2}-o(1)\right)Q^2.
\end{equation}
The second coefficient is sharp.
\end{proposition}
\begin{proof}
If the first inequality fails by a fixed amount, we can embed $F_Q$ one vertex at a time into the complement of a large induced subgraph of $J_Q$. The degeneracy bounds the number of excluded images. We then compare the degeneracy with $e(F_Q)$ and give a construction attaining the second bound.

If $2jd/Q^2\le1-\tau$ on a subsequence, Lemma~\ref{lem:peeling}, with a sufficiently small fixed parameter, gives a set $W$ of linear size with $d\Delta(J_Q[W])\le(1-c_\tau)|W|$. Fix an ordering of $\Vplus(F_Q)$ with at most $d$ earlier neighbours at each vertex. Any partial injection respecting this order and mapping edges to nonedges extends to the next vertex: fewer than $d\Delta(J_Q[W])+2f<|W|$ vertices are excluded. Induction and an arbitrary extension to the isolated vertices give a packing, a contradiction. By the definition of degeneracy, some nonempty induced subgraph has minimum degree $d$. It has at least $d+1$ vertices and hence at least $d(d+1)/2$ edges. Thus $f\ge d(d+1)/2$, and the second bound follows. It is attained asymptotically by $F_Q=K_t$ plus isolates, where $t\to\infty$ and $t^2=o(Q)$, and $J_Q$ the disjoint union of $t-1$ nearly equal cliques: its stability number is $t-1$ and
\[
 e(J_Q)=\frac{Q^2}{2(t-1)}-\frac Q2+O(t).
\]
\end{proof}

\subsection{Additional edges and uncovered pairs}\label{sec:mixed}
For the rest of this section, assume
\begin{equation}\label{eq:setting}
 H=S_{ab}\cup\QQ,\qquad s=e(\QQ)=o(n),\qquad
 e(H)e(G)=(1+\delta)\binom n3,\qquad \delta=O(n^{-1/3}),
\end{equation}
where the union is edge-disjoint, $H,G$ do not pack, and $G$ has an uncovered pair. Put $q=n-2$, $M=\binom n2$, and, on $V(H)\setminus\{a,b\}$, define
\begin{equation}\label{eq:f-s}
 \begin{aligned}
 E(F_a)&=\{uv:auv\in E(\QQ)\},&
 E(F_b)&=\{uv:buv\in E(\QQ)\},\\
 R&=\QQ[V(H)\setminus\{a,b\}],& F&=F_a\cup F_b.
 \end{aligned}
\end{equation}
Thus $f=e(F)\le s_0:=e(F_a)+e(F_b)\le s=s_0+e(R)$. The simple union counts a pair once. By contrast, $s_0$ counts a pair twice when it belongs to both $F_a$ and $F_b$. The product assumption and $\binom n3=qM/3$ also give
\begin{equation}\label{eq:local-size-identity}
 e(G)=\frac{1+\delta}{1+s/q}\,\frac M3
      =(1+o(1))\frac M3.
\end{equation}
We will use the resulting bound $e(G)=O(n^2)$ throughout the local arguments.

Let $X$ count common edges under a uniformly chosen bijection $\pi:V(H)\to V(G)$. For $xy\in\binom{V(G)}2$, put $g(xy)=\E[X\mid\pi(\{a,b\})=\{x,y\}]$. The full pair-star contributes exactly $d_G(xy)$ common edges. Nonpacking gives $g(xy)\ge1$ for every pair, including the uncovered pairs, and the law of total expectation gives $\sum_{xy}g(xy)=M(1+\delta)$. Consequently,
\begin{equation}\label{eq:sharp-surplus}
 \begin{aligned}
 \sigma(G)&\le\sum_{xy:d_G(xy)>0}(g(xy)-1)
            \le\sum_{xy}(g(xy)-1)\\
          &=M\delta=O(n^{5/3}).
 \end{aligned}
\end{equation}
At an uncovered pair write
\[
 J_x=L_G(x)-y,\qquad J_y=L_G(y)-x,\qquad J=J_x\cup J_y,
 \qquad u=e(J).
\]
Then
\begin{equation}\label{eq:degreeunion}
 d_G(x)+d_G(y)=e(J_x)+e(J_y)\ge u.
\end{equation}

\begin{lemma}[An edge-count inequality from uncovered pairs]\label{lem:transfer}\label{sec:transfer}
Let $G$ be an $n$-vertex triple system, put $M=\binom n2$, and let $L_*>0$. If $G$ has an uncovered pair and every such pair satisfies $d_G(x)+d_G(y)\ge L_*$, then
\begin{equation}\label{eq:transfer}
 e(G)\ge\frac{M+2L_*-2(n-2)}{3+6(n-1)/L_*}.
\end{equation}
If $L_*\gg n^{3/2}$, this implies
\begin{equation}\label{eq:transferasymp}
 e(G)\ge M/3+(2/3-o(1))L_*.
\end{equation}
\end{lemma}
\begin{proof}
We bound the number of uncovered pairs by using vertices of large degree as a vertex cover. A single uncovered pair also forces excess codegree at its endpoints. Combining these estimates with the incidence identity gives the result.

The vertices of degree at least $L_*/2$ form a vertex cover of the uncovered-pair graph and number at most $6e(G)/L_*$. Hence $z(G)\le6e(G)(n-1)/L_*$. For an uncovered pair $xy$, let $c_x$ be the number of pairs $xv$, with $v\notin\{x,y\}$, of positive codegree. Since $d_G(xy)=0$,
\[
 \sum_{v\notin\{x,y\}}(d_G(xv)-1)_+=2d_G(x)-c_x\ge2d_G(x)-(n-2).
\]
The analogous pairs incident with $y$ form a disjoint family. Together they contribute at least $2L_*-2(n-2)$ to $\sigma(G)$. Substitution into~\eqref{eq:surplus} proves~\eqref{eq:transfer}. For the asymptotic assertion, the exact identity
\[
 \frac{M+2L_*-2(n-2)}{3+6(n-1)/L_*}
 =\frac M3+\frac{2L_*}{3}
 -\frac{2(n-1)M/L_*+6n-8}{3+6(n-1)/L_*}
\]
shows that the subtracted term is $O(n+n^3/L_*)=o(L_*)$ when $L_*\gg n^{3/2}$.
\end{proof}

Let $C=F\cup\partial_2R$. Since $e(C)\le f+3e(R)$ and $|\Vplus(C)|\le2f+3e(R)$, both quantities are at most $3s$.
\begin{lemma}[A simultaneous vertex ordering]\label{lem:ordering}
Suppose $f>0$ and fix $\eps>0$. The vertices of $\Vplus(C)$ can be ordered so that each vertex has at most
\[
 (1+\eps)\sqrt{2f}
\]
earlier $F$-neighbours, at most $A_\eps\sqrt s$ earlier $C$-neighbours, and belongs to at most $B_\eps s^{2/3}$ triples of $R$ whose other two vertices are earlier. Here $A_\eps,B_\eps$ depend only on $\eps$. When $f=0$, the first bound is zero and the other two bounds still hold with absolute constants.
\end{lemma}
\begin{proof}
On every nonempty vertex subset, we find a vertex satisfying all three degree bounds in the induced graphs and triple system. Removing such vertices and reversing their order gives the required ordering.

Put $D=(1+\eps)\sqrt{2f}$ and $\gamma=1-(1+\eps)^{-2}$. On every remaining $t$-set, at least $\gamma t$ vertices have $F$-degree at most $D$: this is automatic for $t-1\le D$. Otherwise, the number of vertices exceeding the bound is at most $2f/D<t/(1+\eps)^2$. Take $A_\eps=18/\gamma$ and $B_\eps=9/\gamma$. The sums of $C$-degrees and $R$-degrees are at most $6s$ and $3s$. Thus fewer than $\gamma t/3$ vertices violate each auxiliary bound, using these sums when $t\ge\sqrt s$ or $t\ge s^{1/3}$, respectively, and the trivial degree bounds otherwise. Thus every nonempty vertex set contains a vertex satisfying all three bounds in the induced graphs and triple system. We successively remove such vertices and reverse their order. If $f=0$, only the two auxiliary bounds are needed.
\end{proof}

\begin{proposition}[Preliminary bounds for additional edges]\label{prop:tradeoff}\label{prop:local}
Under~\eqref{eq:setting}, eventually $f>0$ and, uniformly over uncovered pairs,
\begin{equation}\label{eq:localsharp}
 u\sqrt{2f}\ge(1-o(1))n^2/2.
\end{equation}
Consequently,
\begin{equation}\label{eq:mainbound}
 \delta\ge\frac{s}{n-2}+\frac{\sqrt2-o(1)}{\sqrt f},
 \qquad f,s_0,s=\Theta(n^{2/3}).
\end{equation}
\end{proposition}
\begin{proof}
We map the centre pair to an uncovered pair and extend the map using the simultaneous vertex ordering. If the link union is too small, the degree and codegree bounds leave an available image at every step. The resulting contradiction gives the local bound, which we then convert into a product inequality.

If $s=0$, mapping $ab$ to an uncovered pair already gives a packing. Hence $s\ge1$. Fix an uncovered pair $xy$ and prescribe $a\mapsto x$, $b\mapsto y$. No edge of $S_{ab}$ then has an image in $G$. On $V(G)\setminus\{x,y\}$, define the graph $P$ by
\[
 L=\lceil n^{1/4}\rceil,\qquad E(P)=\{zt:d_G(zt)>L\},\qquad
 T=n^{23/24}/\sqrt s.
\]
By~\eqref{eq:sharp-surplus}, $e(P)=O(n^{17/12})$. Delete vertices of $P$-degree exceeding $T$. This loses $O(n^{11/24}\sqrt s)=o(n)$ vertices and leaves a set $W_0$ of size $Q_0=(1-o(1))n$ with $\Delta(P[W_0])\le T$.

First suppose that $f=0$ along a subsequence. Use the two auxiliary bounds of Lemma~\ref{lem:ordering} to map $\Vplus(C)$ into $W_0$, requiring images of $C$-edges to be nonedges of $P$ and images of $R$-edges to avoid $G$. At each extension, the number of excluded vertices is at most
\[
 A\sqrt s\,T+B s^{2/3}L+3s
 =O(n^{23/24}+n^{11/12})+o(n)=o(n),
\]
where $A,B$ are absolute constants. The two earlier vertices of each completed triple form a $C$-edge and hence have at most $L$ completing vertices in $G$. Since $|W_0|=(1-o(1))n$, induction and an arbitrary extension on the remaining vertices give a packing, a contradiction. Thus eventually $f>0$.

Suppose now that, on a subsequence and for a fixed $\tau\in(0,1)$, there is an uncovered pair with $2u\sqrt{2f}/n^2\le1-\tau$. Choose $xy$ to be such a pair and use the set $W_0$ just constructed. Choose a fixed $\eps>0$ with $(1+\eps)^2(1-\tau)<1-\tau/2$. Apply Lemma~\ref{lem:peeling} to $J[W_0]$ with edge bound $u$, obtaining a set $W'$ of size $w=\Omega_\eps(n)$ and
\begin{equation}\label{eq:hostdeg}
 \Delta(J[W'])\le(1+\eps)\frac{2u}{Q_0(Q_0-1)}(w-1).
\end{equation}
Embed $\Vplus(C)$ in the order of Lemma~\ref{lem:ordering}. Require $F$-edges to avoid $J$, $C$-edges to avoid $P$, and triples of $R$ to avoid $G$. The first condition excludes at most
\[
 (1+\eps)\sqrt{2f}\,\Delta(J[W'])
 \le(1+\eps)^2(1-\tau+o(1))w\le(1-c_\tau)w
\]
vertices. The other conditions and the vertices already in the image exclude at most
\[
 A_\eps\sqrt s\,T+B_\eps s^{2/3}L+3s
 =O_\eps(n^{23/24}+n^{11/12})+o(n)=o(n).
\]
For each triple, its two earlier vertices form a $C$-edge whose image is a nonedge of $P$, so at most $L$ vertices complete it to an edge of $G$. Induction extends the partial injection to a packing, a contradiction. If the bound were not uniform, we could choose a sequence of uncovered pairs giving the same contradiction. This proves~\eqref{eq:localsharp}.

Let $L_*$ be the minimum of $d_G(x)+d_G(y)$ over all uncovered pairs. Uniformity in~\eqref{eq:localsharp} and~\eqref{eq:degreeunion} gives
\[
 L_*\ge(1-o(1))\frac{n^2}{2\sqrt{2f}}\gg n^{3/2},
\]
since $f\le s=o(n)$. Apply Lemma~\ref{lem:transfer}. To relate this estimate to the product, note that the identity
\begin{equation}\label{eq:excess-conversion}
 \delta=\frac{s}{q}
       +\frac{3(q+s)}{qM}\left(e(G)-\frac M3\right)
\end{equation}
follows from $\binom n3=qM/3$ and $e(H)=q+s$. It yields
\[
 \delta\ge\frac{s}{q}
 +(2-o(1))\left(1+\frac{s}{q}\right)\frac{L_*}{M}
 \ge\frac{s}{q}+\frac{\sqrt2-o(1)}{\sqrt f}.
\]
Since $\delta=O(n^{-1/3})$, this forces $s=O(n^{2/3})$ and $f=\Omega(n^{2/3})$. The remaining bounds follow from $f\le s_0\le s$.
\end{proof}
\section{Two-colour graph packing}\label{sec:matching-budget}\label{sec:unrestricted-graphs}
\begin{theorem}[Sharp two-colour packing with few nonisolated vertices]\label{thm:two-colour}
Let $A_Q,B_Q$ be simple graphs on a common $Q$-vertex set, and let $J_{1,Q},J_{2,Q}$ be simple graphs on another common $Q$-vertex set. Suppose
\[
 s_Q=e(A_Q)+e(B_Q)\longrightarrow\infty,\qquad
 |\Vplus(A_Q\cup B_Q)|=o(Q).
\]
Put $p_Q=e(J_{1,Q})+e(J_{2,Q})$. If neither pairing of the colour classes admits a two-colour packing, then
\begin{equation}\label{eq:sharp-two-colour}
 p_Q\sqrt{s_Q}\ge(1-o(1))\frac{Q^2}{2}.
\end{equation}
The coefficient $1/2$ is asymptotically optimal. The graphs $J_{1,Q},J_{2,Q}$ may have arbitrary, overlapping edge sets.
\end{theorem}
\subsection{Matching deficiencies}
We begin with a consequence of the Tutte--Berge formula for two complements. Throughout this section, complements have the displayed vertex set. The minimum degree in the next lemma is that of the \emph{simple union}, whereas its size bound counts both labels. This distinction is essential.

\begin{lemma}[A size inequality for two matching deficiencies]\label{lem:barrier-budget}
Let $k,t$ be positive integers with $k<t\le2k$. Let $A,B$ be graphs on a common vertex set $V$ of size $t$, with $\delta(A\cup B)\ge k$. If
\[
 \nu(\overline A)<t-k,\qquad \nu(\overline B)<t-k,
\]
then
\begin{equation}\label{eq:barrier-budget}
 e(A)+e(B)\ge k^2-2t.
\end{equation}
\end{lemma}
\begin{proof}
The Tutte--Berge formula gives many odd components in each complement after deleting a suitable vertex set. We use these components to find two explicit subgraphs, allowing at most $2t$ added edges. Counting their edges together with the remaining degree deficits proves the inequality.

Put $h=2k-t\ge0$, $A_1=A$, and $A_2=B$. For each $i$, apply Corollary~\ref{cor:standard-odd-components} to $\overline{A_i}$ with $N=t$ and $m=t-k-1$. This gives a set $I_i$, of size $a_i$, for which
\[
 \odd(\overline{A_i}-I_i)\ge a_i+t-2(t-k-1)=a_i+h+2.
\]
Since $a_i+h+2\le t-a_i$, necessarily $a_i\le t-k-1$.

Partition $V\setminus I_i$ into exactly $a_i+h+2$ sets of odd order, each a union of components of $\overline{A_i}-I_i$. To do so, attach every even-order component to one odd-order component, and then combine three odd parts at a time. There is an odd component to start with, and the difference between the original number of odd components and $a_i+h+2$ is a nonnegative even integer by Corollary~\ref{cor:standard-odd-components}. Thus the required partition exists. No edge of $\overline{A_i}$ joins different parts, so all pairs between distinct parts belong to $A_i$.

Choose one representative from each of these parts except one. Let $T_i$ be the set of representatives and $L_i=V\setminus(I_i\cup T_i)$. Write $r_i=|T_i|=a_i+h+1\le k$. Form the graph $P_i$ whose edges are all pairs in $T_i\cup L_i$ with at least one endpoint in $T_i$. An edge of $P_i$ absent from $A_i$ must join a representative to another vertex of the same part of this partition. Summing the part sizes minus one over the represented parts gives at most $t$ such pairs. Consequently
\begin{equation}\label{eq:cone-compression}
 |E(P_i)\setminus E(A_i)|\le t,\qquad
 |I_i|=r_i-h-1,\quad |L_i|=2(k-r_i)+1.
\end{equation}

Figure~\ref{fig:odd-components} illustrates $P_i$. The estimate~\eqref{eq:cone-compression} accounts for every edge that we may have added to $A_i$.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \draw[gtset] (-.55,-.55) rectangle (2.25,1.85);
  \draw[gtset] (4.10,-.55) rectangle (6.40,1.85);
  \draw[gtset] (8.15,-.55) rectangle (10.65,1.85);
  \coordinate (t1) at (0,0);
  \coordinate (t2) at (1.7,0);
  \coordinate (t3) at (.85,1.2);
  \coordinate (l1) at (4.60,1.30);
  \coordinate (l2) at (5.90,1.30);
  \coordinate (l3) at (4.60,.05);
  \coordinate (l4) at (5.90,.05);
  \coordinate (l5) at (5.25,.68);
  \foreach \u in {t1,t2,t3}{
    \foreach \v in {l1,l2,l3,l4,l5}{\draw[black!38,line width=.4pt] (\u)--(\v);}}
  \draw[line width=.8pt] (t1)--(t2)--(t3)--cycle;
  \foreach \v in {t1,t2,t3,l1,l2,l3,l4,l5}{\node[gtvertex] at (\v) {};}
  \node[gtvertex] at (9.40,.65) {};
  \node at (.85,2.22) {$T_i$};
  \node at (5.25,2.22) {$L_i$};
  \node at (9.40,2.22) {$I_i$};
  \node[align=center] at (.85,-1.05) {complete subgraph\\$|T_i|=r_i$};
  \node[align=center] at (5.25,-1.05) {stable set\\$|L_i|=2(k-r_i)+1$};
  \node[align=center] at (9.40,-1.05) {isolated vertices\\$|I_i|=r_i-h-1$};
  \node[fill=white,inner sep=2pt,font=\footnotesize] at (3.20,1.12) {all pairs};
\end{tikzpicture}
\caption{The auxiliary graph $P_i$, illustrated with $k=5$, $t=9$, $h=1$, and $r_i=3$. Thus $|T_i|=3$, $|L_i|=5$, and $|I_i|=1$, as required by~\eqref{eq:cone-compression}. The two choices of these sets, for $i=1,2$, need not coincide.}
\label{fig:odd-components}
\end{figure}

Let $P=P_1\cup P_2$, and put $\widetilde A_i=A_i\cup P_i$. Then
$e(\widetilde A_1)+e(\widetilde A_2)\le e(A)+e(B)+2t$, while
$\delta(\widetilde A_1\cup\widetilde A_2)\ge k$.
Every vertex of degree less than $k$ in $P$ must gain enough incident edges in $\widetilde A_1\cup\widetilde A_2$ to reach degree $k$. Each edge in either $E(\widetilde A_1)\setminus E(P_1)$ or $E(\widetilde A_2)\setminus E(P_2)$ increases the sum of these degrees by at most two. Counting an edge twice when it belongs to both sets only weakens the resulting lower bound. Hence
\begin{equation}\label{eq:degree-repair-budget}
 e(A)+e(B)+2t\ge
 e(P_1)+e(P_2)+\frac12\sum_{v\in V}(k-d_P(v))_+.
\end{equation}
We show that the right side is at least $k^2$.

Interchange the labels so that $u=r_1/k\ge v=r_2/k$. Both numbers lie in $[0,1]$, and $h/k\le v-1/k$. Put $f(x)=2x-3x^2/2$. Since $e(P_i)=\binom{r_i}{2}+r_i[2(k-r_i)+1]$, direct counting gives
\[
 \frac{e(P_1)+e(P_2)}{k^2}
 =f(u)+f(v)+\frac{u+v}{2k}\ge f(u)+f(v).
\]
For $z\in T_i$ one has $d_{P_i}(z)=2k-r_i\ge k$. Thus every vertex of $T_1\cup T_2$ already has degree at least $k$ in $P$. Outside this union, a vertex in neither $I_1$ nor $I_2$ has degree at most $(u+v)k$. A vertex in $I_1\setminus I_2$ has degree at most $vk$. A vertex in $I_2\setminus I_1$ has degree at most $uk$. A vertex in both sets has degree zero. Moreover,
\[
 \frac{|V\setminus(T_1\cup T_2)|}{k}\ge2-u-2v,
 \qquad
 \frac{|I_1\setminus(T_1\cup T_2)|}{k}\ge(u-2v)_+.
\]
Indeed, $|V\setminus(T_1\cup T_2)|\ge t-r_1-r_2$ and $|I_1\setminus(T_1\cup T_2)|\ge |I_1|-r_2=r_1-h-1-r_2$. Substituting $h+1\le r_2$ gives both bounds. No relation between the two partitions is assumed.

If $u+v\le1$, they imply
\[
 \frac1{k^2}\sum_{z\in V}(k-d_P(z))_+
 \ge (1-u-v)(2-u-2v)+u(u-2v)_+.
\]
For $u\ge2v$, subtracting one from the resulting lower bound in~\eqref{eq:degree-repair-budget}, after division by $k^2$, gives
\[
 \frac12\bigl[u(1-u)+v(u-v)\bigr]\ge0.
\]
For $u\le2v$, the difference is
\[
 \frac12[u-2u^2+3uv-v^2]
 \ge\frac12[u-v(u+v)]\ge\frac12(u-v)\ge0.
\]

It remains to consider $u+v\ge1$. If $f(u)+f(v)\ge1$, there is nothing to prove. Otherwise $v<1/3$, since $f(x)\ge1/2$ on $[1/3,1]$. Thus $u\ge1-v>2v$, and vertices in $I_1\setminus(T_1\cup T_2)$ alone contribute at least $(1-v)(u-2v)k^2$ to the degree-deficit sum. The difference
\[
 q_v(u)=f(u)+f(v)+\tfrac12(1-v)(u-2v)-1
\]
is concave in $u\in[1-v,1]$. Its endpoint values are
\[
 q_v(1-v)=\tfrac12v(2-3v)\ge0,
 \qquad q_v(1)=\tfrac12v(1-v)\ge0.
\]
This proves the required lower bound in every case. Formula~\eqref{eq:barrier-budget} now follows from~\eqref{eq:degree-repair-budget}.
\end{proof}

\begin{lemma}[Short augmenting paths in $\overline{A\cap B}$]\label{lem:short-augment}
Let $k,t$ be positive integers with $k<t\le2k$, and let $A,B$ be graphs on the same $t$ vertices. Suppose $\delta(A\cup B)\ge k$ and $e(A)+e(B)\le k^2$. Put $D=A\cap B$ and $L=\overline D$. Every matching $M$ in $L$ of size less than $t-k$ has an $M$-augmenting path of length one or three.
\end{lemma}
\begin{proof}
If no short augmenting path exists, many pairs involving the uncovered vertices must belong to $A\cap B$. We count these pairs and compare the result with the upper bound on $e(A\cap B)$.

Since $e(A\cup B)\ge kt/2$,
\[
 e(D)=e(A)+e(B)-e(A\cup B)\le k(2k-t)/2.
\]
Let $M$ be a matching of size $m<t-k$. The set of vertices not covered by $M$ has size $z=t-2m\ge2k-t+2$. If there is no $M$-augmenting path of length one, all $\binom z2$ pairs of these vertices belong to $D$. If there is also no $M$-augmenting path of length three, the two ends of each edge of $M$ cannot have distinct neighbours outside the vertices covered by $M$. If both ends have an uncovered neighbour, their uncovered neighbourhoods must both be the same singleton. If this does not occur, one end has no uncovered neighbour. In either case at most $z$ of the $2z$ pairs lie in $L$, because $z\ge2$. Hence at least $z$ belong to $D$. It follows that
\[
 e(D)\ge mz+\binom z2=\frac{z(t-1)}2
 \ge\frac{(2k-t+2)k}{2}>\frac{k(2k-t)}2,
\]
a contradiction.
\end{proof}

By Lemma~\ref{lem:standard-berge}, augmentation along a path of length three increases the matching size by one and introduces at most two edges.

\begin{lemma}[Packing with a two-coloured perfect matching]\label{lem:matching-core}
For every $\eta>0$ there is $k_0(\eta)$ such that the following holds. Let $k,t$ be positive integers with $k\ge k_0$ and $k<t\le2k$, and let $A,B$ be graphs on the same $t$ vertices satisfying
\[
 \delta(A\cup B)\ge k,\qquad e(A)+e(B)\le(1-\eta)k^2.
\]
Add $2k-t$ common isolated vertices to $A$ and $B$. The resulting pair packs with every perfect matching on $2k$ vertices whose edges are coloured with two colours, after interchanging the two colour names if necessary.
\end{lemma}
\begin{proof}
We seek a matching on the original vertices whose edges fit the prescribed colour classes. The matching-deficiency bound gives a sufficiently large matching in one complement. When both colours are needed, short augmenting paths enlarge a matching whose edges permit either colour, while controlling the number that permit only one.

The hypotheses are impossible when $\eta\ge1$. For $0<\eta<1$, take $k_0(\eta)=1+\lfloor4/\eta\rfloor$. Write $s=e(A)+e(B)$ and $g=k^2-s$. Then $g\ge\eta k^2>4k\ge2t$. The argument below uses only the finite inequality $g>2t$. Put $\ell=t-k$ and $h=2k-t$. Suppose the prescribed perfect matching has $a$ edges of its more frequent colour and $b$ edges of its other colour, where $a+b=k$ and $a\ge b$. A pair of original vertices permits the first prescribed colour when it is absent from $A$, and permits the second when it is absent from $B$. It is enough to find a matching of size $\ell$ on the original $t$ vertices whose pairs can be mapped to distinct matching edges of permitted colours. Its $t-2\ell=h$ uncovered original vertices can then be paired with the $h$ added isolated vertices. We can map these pairs to the remaining $h$ matching edges, regardless of colour.

Lemma~\ref{lem:barrier-budget} shows that at least one of $\overline A,\overline B$ has a matching of size $\ell$: otherwise $s\ge k^2-2t$, contradicting $g>2t$. If $t\le3k/2$, then $\ell\le k/2\le a$. Interchange the two colour names, if needed, and map this matching to $\ell$ edges of the more frequent colour.

Assume $t>3k/2$. Let $F=A\cup B$, and let $M_0$ be a maximum matching in $\overline F$. Each edge of $M_0$ is absent from both $A$ and $B$, and may therefore be mapped to an edge of either colour. Since $\overline F$ is simple and $\Delta(\overline F)\le\ell-1$, Corollary~\ref{cor:standard-edge-matching}, with $d=\ell$, gives
\[
 |M_0|\ge\frac{e(\overline F)}\ell
 \ge\frac{\binom{t}{2}-s}{\ell}.
\]
If $|M_0|\ge\ell$, we are done. Otherwise put $d=\ell-|M_0|>0$. Since $h\le\ell$ and $k/2<\ell\le k$,
\[
 2d\le\frac{h^2+t-2g}{\ell}
       <\frac{h^2}{\ell}\le h.
\]
For the first inequality, multiply the preceding matching bound by $2\ell$. The strict inequality follows from $g>2t$, and the last from $0\le h\le\ell$.

Starting from $M_0$, apply Lemma~\ref{lem:short-augment} in $\overline{A\cap B}$ until a matching $M$ of size $\ell$ is obtained. Each augmentation introduces at most two new edges. Hence at most $2d$ edges of $M$ lie outside $\overline F$. Each such edge belongs to exactly one of $A,B$, and can be mapped only to the other colour. Every other edge of $M$ can be mapped to either colour.

If $b\ge2d$, let $r_1,r_2$ be the numbers of edges of $M$ permitting only the first and only the second colour. Then $r_1+r_2\le2d\le b\le a$, so each prescribed colour class contains enough edges for its required pairs. After assigning these pairs, the two colour classes still have $k-r_1-r_2\ge\ell-r_1-r_2$ unused edges in total, and every remaining pair permits both colours. Thus all $\ell$ pairs can be assigned. If $b<2d$, then $b<h$, so $a=k-b>k-h=\ell$. Use instead the matching of size $\ell$ in one of $\overline A,\overline B$ already established, interchanging the two colour names if necessary. In either case complete the bijection using the $h$ auxiliary isolated vertices as described at the beginning. We keep the chosen correspondence between the colour names throughout.
\end{proof}

\begin{samepage}
\begin{remark}[A finite sufficient condition]\label{rem:finite-matching-condition}
The proof establishes the following finite statement: if $k,t$ are positive integers with $k<t\le2k$, and $A,B$ are graphs on the same $t$ vertices satisfying $\delta(A\cup B)\ge k$ and
\[
 e(A)+e(B)<k^2-2t,
\]
then, after adjoining $2k-t$ common isolated vertices, $(A,B)$ packs with every two-coloured perfect matching on $2k$ vertices, with one fixed correspondence between the colours. No further lower bound on $k$ is needed for this finite form. The preceding lemma follows because $k>4/\eta$ implies $\eta k^2>2t$.
\end{remark}
\end{samepage}

\subsection{Packing with an arbitrary pair of graphs}

The following lemma adapts Lov\'aszs partition-minimization argument~\cite{LovaszDecomp} to edge weights in $\{1,2\}$. We include the short proof in this form.

\begin{lemma}[A partition into induced matchings]\label{lem:matching-class}
Let $K$ be a graph on at least one vertex whose present edges have integer weights in $\{1,2\}$, and let $D$ be its maximum weighted degree. Its vertex set has a partition into $r=\lfloor D/2\rfloor+1$ possibly empty parts, such that each induced subgraph is a matching and every edge in it has weight one. One part has size at least $2|V(K)|/(D+2)$.
\end{lemma}
\begin{proof}
We minimize the total edge weight within the parts. Moving a vertex with weighted degree at least two to a better part would decrease this quantity, so every induced part must be a matching of edges of weight one.

Choose an $r$-partition minimizing the total weight of edges within parts. If a vertex has within-part weighted degree at least two, then, as $2r>D$, some other part gives it weighted degree at most one. Moving this vertex to that part strictly decreases the total weight of edges within parts, contradicting minimality. Consequently every within-part weighted degree is at most one. In particular, no doubled edge occurs within a part, and the edges of weight one form a matching. The size estimate follows by averaging.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two-colour}]
We first find a large induced subgraph of the target graphs with bounded weighted degree. Inside it, an induced matching accommodates the part of $A\cup B$ with large minimum degree. We then extend the injection in reverse deletion order, keeping one correspondence between the two colours throughout.

Write $Q$ for the order, $s=e(A)+e(B)$, and $p=e(J_1)+e(J_2)$. Suppose on a contrary subsequence that
\begin{equation}\label{eq:graph-contrary-margin}
 2p\sqrt s\le(1-\tau)Q^2
\end{equation}
for a fixed $\tau\in(0,1)$. The case $p=0$ is immediate. Choose fixed $\eps,\gamma>0$, depending only on $\tau$, so that
\[
 (1+\eps)(1+\gamma)(1-\tau)<1-\tau/2,
\]
and put $k=\lceil(1+\gamma)\sqrt s\rceil$. Put $v=|\Vplus(A\cup B)|$. Simplicity gives $s\le2\binom v2=v(v-1)$, so $k\le(1+\gamma)v+1=o(Q)$. Also $k\to\infty$ because $s\to\infty$.

Apply Lemma~\ref{lem:peeling} to the weighted graph $K=J_1+J_2$, with size upper bound $p$. This gives a set $W$, with $w=|W|=\Omega_\eps(Q)$, whose maximum weighted degree $D$ satisfies
\[
 D\le(1+\eps)\frac{2p}{Q(Q-1)}(w-1),
 \qquad kD\le(1-c_\tau)w
\]
for some fixed $c_\tau>0$ and sufficiently large $Q$. Since $k=o(w)$, we also have $k(D+2)\le w$ for sufficiently large $Q$. Lemma~\ref{lem:matching-class} gives a set of at least $2w/(D+2)\ge2k$ vertices inducing a matching whose edges all have weight one. Restrict to $2k$ vertices. The number of vertices not covered by the induced matching is even. Pair those vertices and give each added edge either colour. This produces a two-coloured perfect matching. Every packing with this enlarged edge set is also a packing with the original induced graphs.

Starting with the simple graph $A\cup B$, successively delete vertices of degree less than $k$ until none remains. Let $U$ be the remaining vertex set. If $U\ne\varnothing$, then
\[
 k<|U|\le\frac{2s}{k}<2k,\qquad
 e(A[U])+e(B[U])\le s\le(1-\eta)k^2
\]
with $\eta=1-(1+\gamma)^{-2}>0$. By Lemma~\ref{lem:matching-core}, the graphs $A[U],B[U]$ pack with the chosen perfect matching after interchanging the colour names, if necessary. Retain only the injection on $U$. We may use the other target vertices when extending this injection. If $U=\varnothing$, choose either correspondence between the colour names.

Extend the injection to the remaining nonisolated vertices in reverse deletion order, with images in $W$. Each such vertex has fewer than $k$ earlier neighbours in $A\cup B$, including its neighbours in $U$. The image of one earlier neighbour excludes at most $D$ vertices, even if the pair belongs to both $A$ and $B$. At most $o(Q)=o(w)$ vertices have already been used. Thus fewer than $kD+o(w)<w$ vertices are excluded at each extension. Induction gives an injection on all nonisolated vertices. Extend it arbitrarily to the isolated vertices. This contradicts the assumed failure of both correspondences between the colour names.

For sharpness, take $A,B$ to be copies of $K_t$ on disjoint vertex sets, with isolated vertices elsewhere, where $t\to\infty$ and $t=o(Q)$. Let $J_1$ be the disjoint union of $t-1$ complete graphs of nearly equal order and let $J_2$ be empty. Since $\alpha(J_1)=t-1$, neither $A$ nor $B$ can be mapped into $\overline{J_1}$. Thus both correspondences between the colour names fail. Here
\[
 s=t(t-1),\qquad
 p=\frac{Q^2}{2(t-1)}-\frac Q2+O(t),\qquad
 p\sqrt s=(1+o(1))Q^2/2.
\]
\end{proof}
\section{Extending graph packings in the presence of triples}\label{sec:sharp-mixed}
We return to~\eqref{eq:setting}. The edge sets of $F_a,F_b$, and those of $J_x,J_y$, may overlap arbitrarily. Put
\[
 s_0=e(F_a)+e(F_b),\qquad s=s_0+e(R),\qquad F=F_a\cup F_b.
\]
Proposition~\ref{prop:tradeoff} gives
\begin{equation}\label{eq:scale-normalization}
 s_0,s=\Theta(n^{2/3}).
\end{equation}
These asymptotic orders follow from the preliminary uncoloured estimate, independently of Theorem~\ref{thm:two-colour}.

\begin{theorem}[The sharp local bound with additional triples]\label{thm:unrestricted-repair}
Under~\eqref{eq:setting}, uniformly over all uncovered pairs $xy$ of $G$, one has
\begin{equation}\label{eq:unrestricted-local}
 \bigl(d_G(x)+d_G(y)\bigr)\sqrt{s_0}
 \ge(1-o(1))\frac{n^2}{2}.
\end{equation}
The conclusion allows arbitrary triples in $R$ and arbitrary overlap between the two edge sets.
\end{theorem}
\begin{proof}
We first embed the vertices of large degree and account for all triples meeting them. We then use alteration to find a set on which the remaining triple conditions disappear, and apply the two-colour packing theorem to an induced subgraph of large minimum degree. A degree bound allows us to extend the same injection to the remaining vertices.

At a selected uncovered pair let
\[
 J_1=L_G(x)-y,\quad J_2=L_G(y)-x,\quad
 K=J_1+J_2,\quad p=e(J_1)+e(J_2).
\]
The bound~\eqref{eq:sharp-surplus} on the sum of excess codegrees gives $\sigma(G)=O(n^{5/3})$. The two families of pairs incident with $x$ and with $y$ give $2p-2(n-2)\le\sigma(G)$, so $p=O(n^{5/3})$. Proposition~\ref{prop:tradeoff} also implies $p>0$ for sufficiently large $n$. A failure of~\eqref{eq:unrestricted-local} selects a subsequence and $\tau>0$ such that
\begin{equation}\label{eq:mixed-contrary}
 \frac{2p\sqrt{s_0}}{n^2}\le1-\tau.
\end{equation}
We may take $0<\tau<1$. Fix $\eps,\gamma>0$ sufficiently small that
\[
 (1+\eps)(1+\gamma)(1-\tau)<1-\tau/2,
 \qquad (1+3\eps)(1-\tau)<1-\tau/2.
\]
These constants are independent of $n$. We will construct a packing, choosing between $a\mapsto x,b\mapsto y$ and $a\mapsto y,b\mapsto x$ after embedding the set $U$ defined below.

\paragraph{Degree and codegree bounds.}
Set $L=\lceil n^{1/4}\rceil$ and, on $V(G)\setminus\{x,y\}$, define the graph $P$ by
\[
  E(P)=\{uv:d_G(uv)>L\}.
\]
Then $e(P)\le\sigma(G)/(L-1)=O(n^{17/12})$. Remove vertices of $G$ of $P$-degree greater than $n^{1/2}$, and also all vertices of $G$-degree greater than $n^{7/6}$. At most $O(n^{11/12})+O(n^{5/6})=o(n)$ vertices are removed, since $e(G)=O(n^2)$. On the remaining $Q_0=(1-o(1))n$ vertices, all $P$-degrees are at most $n^{1/2}$ and all global $G$-degrees are at most $n^{7/6}$.

Apply Lemma~\ref{lem:peeling} to the restriction of $K$ to these $Q_0$ remaining vertices, retaining $p$ as an upper bound for its total edge weight. Using the fixed parameter $\eps$ above, obtain a set $W$ of size $w=\Omega_\eps(n)$ on which
\begin{equation}\label{eq:mixed-reservoir-degree}
 \Delta(K[W])\le D:=(1+\eps)\frac{2p}{Q_0(Q_0-1)}(w-1)=O(n^{2/3}).
\end{equation}
Set $k=\lceil(1+\gamma)\sqrt{s_0}\rceil$. The fixed choices of $\eps,\gamma$ and the contrary inequality imply
\begin{equation}\label{eq:tail-margin}
 kD\le(1-c_\tau)w
\end{equation}
for a fixed $c_\tau>0$ and all sufficiently large terms.

\paragraph{Vertices of large degree.}
On $V(H)\setminus\{a,b\}$ let $C=F\cup\partial_2R$. Thus $e(C)\le3s$. Put
\[
 E=\{v:d_C(v)>s^{2/3}\text{ or }d_R(v)>s^{2/3}\}.
\]
The two degree sums give $|E|\le9s^{1/3}=O(n^{2/9})$. Every vertex of $V(H)\setminus(\{a,b\}\cup E)$ has degree at most $s^{2/3}=O(n^{4/9})$ in both $C$ and $R$, with all degrees measured in $C$ and $R$ before any vertices are removed.

We first construct an injection $\phi$ from $E$ to $W$ such that no pair in $\phi(E)$ is an edge of $K$ or $P$, and no triple in $\phi(E)$ is an edge of $G$. These stronger conditions hold for either correspondence between the colour names. Induction extends this injection one vertex at a time, since the number of excluded vertices is at most
\[
 |E|D+|E|n^{1/2}+\binom{|E|}{2}L+|E|
 =O(n^{8/9}+n^{13/18}+n^{25/36})=o(n).
\]
For the triple term, the previously embedded pairs avoid $P$ and hence have at most $L$ completions. Thus the required injection on $E$ exists.

Delete from $W$ the vertices of $\phi(E)$, their neighbours in $K$ and $P$, and every vertex completing a pair in $\phi(E)$ to an edge of $G$. By the same bounds only $o(n)$ vertices are deleted. Consequently all graph conditions involving $E$, and all triples with two vertices in $E$, are satisfied by any later injection into the remaining set.

Let $J_E$ be the union of the links in $G$ of the images of $E$, restricted to the remaining vertices. Its number of edges is at most
\[
 |E|n^{7/6}=O(n^{25/18}).
\]
Remove vertices of $J_E$-degree greater than $n^{1/2}$, losing another $O(n^{8/9})=o(n)$ vertices. Denote the resulting set by $W_2$, where $|W_2|=w-o(n)$, and put $P^*=P\cup J_E$ on $W_2$. Then
\begin{equation}\label{eq:auxiliary-degree}
 e(P^*)=O(n^{17/12}),\qquad
 \Delta(P^*)\le2n^{1/2},\qquad
 \Delta(K[W_2])\le D.
\end{equation}
If the images of the other two vertices of a triple of $R$ form a nonedge of $J_E$, that triple cannot have its image in $G$. We therefore avoid every triple meeting $E$ in exactly one vertex by requiring the image of its other pair to avoid $J_E$.

\paragraph{An induced subgraph of large minimum degree.}
Successively delete vertices of degree less than $k$ from $F-E$, and let $U$ be the set that remains. If $U\ne\varnothing$, then
\[
 k<|U|\le2s_0/k=O(n^{1/3}),\qquad
 e(F_a[U])+e(F_b[U])\le s_0.
\]
In the reverse deletion order, each vertex outside $E\cup U$ has fewer than $k$ earlier neighbours in $F$ outside $E$. If $U=\varnothing$, choose either correspondence between the colour names and proceed to the final extension. Suppose henceforth that $U\ne\varnothing$.

\paragraph{A random set and alteration.}
Choose uniformly an $m$-set $Z_0\subseteq W_2$, with $m=\lfloor n^{5/12}\rfloor$. From~\eqref{eq:auxiliary-degree} and $e(G)=O(n^2)$,
\[
  \E[e(P^*[Z_0])]=e(P^*)\frac{(m)_2}{(|W_2|)_2}=O(n^{1/4}),\qquad
  \E[e(G[Z_0])]=e(G[W_2])\frac{(m)_3}{(|W_2|)_3}=O(n^{1/4}).
\]
Moreover, by~\eqref{eq:mixed-reservoir-degree},
\[
 \begin{aligned}
 \E[e(K[Z_0])]
 &=e(K[W_2])\frac{m(m-1)}{|W_2|(|W_2|-1)}\\
 &\le\frac{D\,m(m-1)}{2(|W_2|-1)}
 \le(1+2\eps)\frac{pm^2}{n^2}.
 \end{aligned}
\]
The last inequality holds for sufficiently large $n$, since $|W_2|=w-o(n)$, $w=\Omega_\eps(n)$, and $Q_0/n\to1$. By Markov's inequality, the event $e(K[Z_0])\le(1+3\eps)pm^2/n^2$ has probability at least $\eps/(1+3\eps)$. Also
\[
 \Prb\bigl(e(P^*[Z_0])+e(G[Z_0])>n^{1/3}\bigr)=O(n^{-1/12}).
\]
Consequently the probability that both requirements hold is at least $\eps/(1+3\eps)-O(n^{-1/12})>0$ for sufficiently large $n$. Choose such a set $Z_0$. This argument uses only the union bound and does not assume that the two events are independent.

Delete one vertex from each auxiliary edge and each triple present in that choice. The resulting set $Z$ has size
\[
 Q=m-O(n^{1/3})=(1-o(1))m,
\]
and satisfies
\begin{equation}\label{eq:clean-slice}
  e(P^*[Z])=e(G[Z])=0,\qquad
 e(K[Z])\le(1+3\eps)pm^2/n^2.
\end{equation}
Thus every injection of $U$ into $Z$ automatically satisfies the conditions imposed by triples of $R[U]$ and edges of $P^*$. Only the two graph edge sets need to be considered on $U$.

Put $s_U=e(F_a[U])+e(F_b[U])$. Since $F[U]$ has minimum degree at least $k$, we have $s_U\ge k(k+1)/2\to\infty$. Also $|U|=O(n^{1/3})=o(Q)$. By~\eqref{eq:mixed-contrary} and~\eqref{eq:clean-slice},
\[
 \frac{2e(K[Z])\sqrt{s_U}}{Q^2}
 \le(1+3\eps)(1-\tau+o(1))<1-\tau/2
\]
for sufficiently large $n$, by the fixed choice of $\eps$. Add isolated vertices to $F_a[U],F_b[U]$ to obtain two graphs of order $Q$. The set of vertices nonisolated in their union has size at most $|U|=o(Q)$, so Theorem~\ref{thm:two-colour} applies, even though their sizes need not be $o(Q)$. It gives an injection of $U$ into $Z$ that avoids $J_1,J_2$ in one correspondence between the colour names. Fix that correspondence for the rest of the proof, and retain only the injection on $U$. Since $e(G[Z])=e(P^*[Z])=0$, all triples of $R[U]$ and all auxiliary pairs in $U$ are also avoided. The restrictions used to define $W_2$ and $P^*$ also ensure that every triple meeting $E$ avoids $G$.

Figure~\ref{fig:extension-sets} shows the vertex sets used for these partial injections. Vertices outside $E\cup U$ may use any unused vertex of $W_2$, including those in $Z$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \node[anchor=south] at (2,5.48) {$\Vplus(C)$};
  \draw[gtset] (0,0) rectangle (4,5.35);
  \draw[gtset] (.35,3.75) rectangle (3.65,4.88);
  \draw[gtset] (.35,2.05) rectangle (3.65,3.18);
  \draw[gtset] (.35,.35) rectangle (3.65,1.48);
  \node[align=center] at (2,4.315) {$E$\\$|E|=O(n^{2/9})$};
  \node[align=center] at (2,2.615) {$U$\\$|U|=O(n^{1/3})$};
  \node[align=center,font=\footnotesize] at (2,.915)
    {$\Vplus(C)\setminus(E\cup U)$\\remaining vertices};
  \node[anchor=south] at (10.3,5.48) {$W\subseteq V(G)\setminus\{x,y\}$};
  \draw[gtset] (7.45,0) rectangle (13.15,5.35);
  \node[align=center] at (10.3,4.46) {$\phi(E)\subseteq W\setminus W_2$};
  \foreach \x in {9.7,10.3,10.9}{\node[gtvertex] at (\x,3.96) {};}
  \draw[gtset] (7.85,.3) rectangle (12.75,3.55);
  \node[anchor=north east,font=\footnotesize] at (12.55,3.38)
    {$W_2$, $|W_2|=\Theta(n)$};
  \draw[gtset,fill=black!3] (8.55,1.7) rectangle (12.05,2.86);
  \node[align=center,font=\footnotesize] at (10.3,2.28)
    {$Z$, $|Z|=(1-o(1))n^{5/12}$\\$e(G[Z])=e(P^*[Z])=0$};
  \node[align=center,font=\footnotesize] at (10.3,.9)
    {unused vertices of $W_2$\\extend the same injection};
  \draw[gtmap] (3.65,4.315)--node[above,font=\footnotesize] {first} (7.85,4.315);
  \draw[gtmap] (3.65,2.615)--node[above,font=\footnotesize] {then} (8.55,2.615);
  \draw[gtmap] (3.65,.915)--node[above,font=\footnotesize] {finally} (7.85,.915);
\end{tikzpicture}
\caption{Partial injections in Theorem~\ref{thm:unrestricted-repair}. We pack the two graphs on $U$ in $Z$, then map the remaining vertices to unused vertices of $W_2$. All conditions involving $E$ remain in force. Outlines represent vertex sets, not hyperedges, and are not to scale.}
\label{fig:extension-sets}
\end{figure}

\paragraph{Extension to the remaining vertices.}
Extend the injection to $\Vplus(C)\setminus(E\cup U)$ in reverse deletion order, choosing images in $W_2$ and preserving the fixed correspondence between the colour names. Fewer than $k$ earlier $F$-neighbours outside $E$ exclude at most $(k-1)D$ choices. Conditions involving an $F$-neighbour in $E$ exclude no further vertices, because the relevant neighbours of $\phi(E)$ have already been deleted. Require also that the image of every $C$-edge with both ends outside $E$ be a nonedge of $P^*$. Pairs meeting $E$ already have their images outside $P$. The additional number of excluded choices is at most
\[
 2s^{2/3}n^{1/2}=O(n^{17/18})=o(n).
\]
If $v$ is the next vertex in the ordering, at most $d_R(v)\le s^{2/3}$ triples of $R$ containing $v$ have both other vertices already mapped. In each, the images of the other two vertices form a nonedge of $P$, including when either or both vertices belong to $E$. There are at most $L$ completing vertices for each such pair in $G$. The additional number of excluded choices is therefore at most
\[
 s^{2/3}L=O(n^{25/36})=o(n).
\]
At most $3s=o(n)$ vertices have already been used. Writing $|W\setminus W_2|=r_n=o(n)$, the number of available vertices at each extension is at least $w-r_n-(k-1)D-o(n)\ge c_\tau w-o(n)>0$, by~\eqref{eq:tail-margin} and $w=\Omega_\eps(n)$. The injection therefore extends to every vertex of $\Vplus(C)$. Extend it arbitrarily to the remaining vertices outside $\{a,b\}$, and map $a,b$ to $x,y$ in the chosen order. Since $xy$ is uncovered, no edge of $S_{ab}$ has an image in $G$. Thus we have a packing, a contradiction.

If the estimate were not uniform over uncovered pairs, a sequence of such pairs would give the contradiction above. This proves~\eqref{eq:unrestricted-local}.
\end{proof}

\begin{corollary}[The sharp inequality for additional edges]\label{cor:sharp-tradeoff}
Under~\eqref{eq:setting}, with no assumptions on either pair of colour classes,
\begin{equation}\label{eq:final-tradeoff}
 \delta\ge\frac{s}{n-2}+\frac{2-o(1)}{\sqrt{s_0}}
 \ge\frac{s}{n-2}+\frac{2-o(1)}{\sqrt s}.
\end{equation}
Consequently $\liminf n^{1/3}\delta\ge3$.
\end{corollary}
\begin{proof}
We apply the sharp local bound at an uncovered pair with minimum endpoint degree sum, then use Lemma~\ref{lem:transfer} to bound $e(G)$. An elementary minimization gives the coefficient $3$.

Choose an uncovered pair with minimum endpoint degree sum $p_*$. Theorem~\ref{thm:unrestricted-repair} gives
\[
 p_*\ge(1-o(1))n^2/(2\sqrt{s_0})\gg n^{3/2}.
\]
This is a lower bound at every uncovered pair, so Lemma~\ref{lem:transfer} gives
\[
 e(G)\ge M/3+(2/3-o(1))p_*.
\]
Apply~\eqref{eq:excess-conversion}, with $q=n-2$. Since $M=\binom n2$, we obtain
\[
 \begin{aligned}
 \delta&\ge\frac{s}{q}
   +(2-o(1))\left(1+\frac{s}{q}\right)\frac{p_*}{M}\\
 &\ge\frac{s}{q}+\frac{2-o(1)}{\sqrt{s_0}}
  \ge\frac{s}{q}+\frac{2-o(1)}{\sqrt{s}}.
 \end{aligned}
\]
This proves~\eqref{eq:final-tradeoff}. Since $s_0\le s=\Theta(n^{2/3})$, put $x=s/q^{2/3}$. Multiplication by $q^{1/3}$ gives $q^{1/3}\delta\ge x+2/\sqrt{x}-o(1)$. For $x>0$,
\[
 x+\frac2{\sqrt x}-3=\frac{(\sqrt x-1)^2(\sqrt x+2)}{\sqrt x}\ge0,
\]
with equality only at $x=1$. By~\eqref{eq:scale-normalization}, $x$ is bounded above and bounded away from zero, so the displayed error is $o(1)$. As $q/n\to1$, the asserted lower limit follows.
\end{proof}

\section{The extremal theorem and consequences}\label{sec:classification}
\begin{proof}[Proof of Theorem~\ref{thm:classification}]
The structural theorem reduces a contrary sequence to a full pair-star with additional edges. The sharp inequality for those edges then forces a product excess of at least $(3-o(1))n^{-1/3}$.

It suffices to consider $0<\eps<3$, since increasing $\eps$ only decreases the permitted product. Suppose there is a contrary sequence of nonpacking pairs satisfying~\eqref{eq:mainthreshold} and none of the listed conditions. For sufficiently large orders, their products are below $2\binom{n}{3}$. A complete system could therefore occur only against a single edge. Hence the pairs are nonexceptional in the sense of Definition~\ref{def:exceptional}.

Put $\delta=e(H_1)e(H_2)/\binom{n}{3}-1$. The elementary expectation bound gives $\delta\ge0$, and the hypothesis gives $\delta=O(n^{-1/3})$. Theorem~\ref{thm:structure} puts the sequence in~\eqref{eq:setting}, after interchanging sides. Proposition~\ref{prop:tradeoff} gives $s_0,s=\Theta(n^{2/3})$. Corollary~\ref{cor:sharp-tradeoff} now gives
\[
 n^{1/3}\delta\ge3-o(1),
\]
contradicting the fixed margin $\eps$. Each exceptional condition prevents a packing: every bijection sends an edge into the complete system, or sends the centre of a full star to a vertex or pair lying in an edge of the other system.
\end{proof}

\begin{corollary}[A small vertex cover of the uncovered-pair graph]\label{cor:holes}
Fix $C>0$. Let $H_n,G_n$ be nonexceptional nonpacking pairs with
\[
 e(H_n)e(G_n)\le(1+C n^{-1/3})\binom{n}{3}.
\]
After interchanging $H_n,G_n$ as in Theorem~\ref{thm:structure}, write $H_n=S_{a_nb_n}\cup\QQ_n$. Then $e(\QQ_n)=\Theta_C(n^{2/3})$. The graph of uncovered pairs of $G_n$ has a vertex cover of size $O_C(n^{1/3})$, and hence has $O_C(n^{4/3})$ edges.
\end{corollary}
\begin{proof}
We take the vertices of sufficiently large degree as a vertex cover. The structure theorem and Proposition~\ref{prop:tradeoff} give $e(\QQ_n)=\Theta_C(n^{2/3})$ and $e(G_n)=O(n^2)$. Theorem~\ref{thm:unrestricted-repair} implies that every uncovered pair has endpoint degree sum at least $c_Cn^{5/3}$. Each such pair therefore meets $\{v:d_{G_n}(v)\ge c_Cn^{5/3}/2\}$, whose size is at most $6e(G_n)/(c_Cn^{5/3})=O_C(n^{1/3})$. Thus this set is the required vertex cover.
\end{proof}

\begin{corollary}[Edge counts and codegrees at the optimal coefficient]\label{cor:optimal-mass}
Let nonexceptional nonpacking pairs satisfy $n^{1/3}\delta\to3$. Interchange the two hypergraphs as in Theorem~\ref{thm:structure}, and use the two link graphs and the additional triple system $F_a,F_b,R$. If $xy$ is any uncovered pair of minimum endpoint degree sum $p_*$, then
\begin{gather*}
 s=(1+o(1))n^{2/3},\qquad s_0=(1+o(1))n^{2/3},\qquad e(R)=o(n^{2/3}),\\
 p_*=(1/2+o(1))n^{5/3},\qquad
 e(G)=\tfrac13\binom{n}{2}+(1/3+o(1))n^{5/3}.
\end{gather*}
Moreover,
\[
  \sum_{uv\in\binom{V(G)\setminus\{x,y\}}2}
       (d_G(uv)-1)_+=o(n^{5/3}).
\]
Thus all but $o(n^{5/3})$ of the sum of excess pair codegrees is contributed by pairs incident with $x$ or $y$. These conclusions do not require $F_a$ and $F_b$ to coincide.
\end{corollary}
\begin{proof}
We first examine when equality can hold asymptotically in the sharp product inequality. This determines the sizes of the additional edge families. The local degree bound and the incidence identity then locate the excess pair codegrees.

Put $\xi=s/n^{2/3}$ and $\upsilon=s_0/n^{2/3}\le\xi$. By Corollary~\ref{cor:sharp-tradeoff},
\[
 3+o(1)\ge\xi+2/\sqrt{\upsilon}\ge\xi+2/\sqrt{\xi}\ge3.
\]
The strict minimum of $z+2/\sqrt z$ occurs at $z=1$, so $\xi,\upsilon\to1$. The local bound gives $p_*\ge(1/2-o(1))n^{5/3}$, whereas Lemma~\ref{lem:transfer} and the product equality give $\delta\ge s/(n-2)+(4-o(1))p_*/n^2$. Thus $p_*=(1/2+o(1))n^{5/3}$. The formula for $e(G)$ follows by expanding $e(H)e(G)=(1+\delta)\binom{n}{3}$ with $e(H)=n-2+s$.

Corollary~\ref{cor:holes} gives $z(G)=O(n^{4/3})$. Consequently $\sigma(G)=3e(G)-\binom{n}{2}+z(G)=(1+o(1))n^{5/3}$. The pairs incident with $x$ or $y$, other than $xy$, contribute $2p_*$ minus the number of such pairs with positive codegree. That number is $O(n)$, so their contribution is $(1+o(1))n^{5/3}$. The contribution of all other pairs is therefore $o(n^{5/3})$.
\end{proof}
\section{Construction and further questions}\label{sec:construction}
\begin{proof}[Proof of Theorem~\ref{thm:upper}]
We adjoin the same clique link at both centres of a full pair-star. In the other triple system, a union of cliques prevents the required link packing, while a Bose triple system on the indices of the parts covers all remaining pairs efficiently. Choosing about $n^{1/3}$ parts gives the desired coefficient.

Choose an integer $r\equiv3\pmod6$ with $r=n^{1/3}+O(1)$, and put $t=r+1$, $q=n-2$. To define $H$, take distinct vertices $a,b$, a disjoint $q$-set $U$, and a subset $T\subset U$ with $|T|=t$. Set
\[
 H=S_{ab}\cup\{auv,buv:uv\in\tbinom T2\}.
\]
Then
\begin{equation}\label{eq:source-upper}
 e(H)=q+t(t-1).
\end{equation}

To define $G$, take distinct vertices $x,y$ and partition its $q$ other vertices into $r$ parts whose orders differ by at most one. Let $J$ be the disjoint union of the complete graphs on these parts. Then
\[
 \alpha(J)=r<t,\qquad
 B:=e(J)=\frac{q^2}{2r}-\frac q2+O(r).
\]
In each part put the edges of a spanning cycle into $J_x$, and all remaining clique edges into $J_y$. For sufficiently large $n$, each part has at least four vertices, both subgraphs have no isolated vertices, and $E(J)=E(J_x)\mathbin{\dot\cup}E(J_y)$. Include $xuv$ in $E(G)$ for each $uv\in E(J_x)$, and $yuv$ for each $uv\in E(J_y)$.

It remains to cover all pairs between distinct parts using triples inside the $q$-set. Such a cover uses
\begin{equation}\label{eq:cross-cover}
 \frac13\left(\binom{q}{2}-B\right)+O(nr)
\end{equation}
triples, as follows. On the indices of the parts, we use the Bose construction~\cite{Bose}, whose pair-covering property we verify here. Write $r=3h$ with $h$ odd, and let $\mathbb Z_h$ denote the integers modulo $h$. On $\mathbb Z_h\times\mathbb Z_3$ take the triples
\[
 \{(\xi,0),(\xi,1),(\xi,2)\}\quad(\xi\in\mathbb Z_h)
\]
and
\[
 \{(\xi,i),(\zeta,i),((\xi+\zeta)/2,i+1)\},\qquad
 \{\xi,\zeta\}\in\binom{\mathbb Z_h}2,\quad i\in\mathbb Z_3.
\]
Here division by two is in $\mathbb Z_h$, and $i+1$ is taken modulo three. These triples form a Steiner triple system on the $r$ indices. Each pair at the same level occurs in one displayed triple. Each pair at different levels with unequal first coordinates has a unique displayed completion. The vertical triples cover all remaining pairs.

Pad each vertex part to the same size $\ell=\lceil q/r\rceil$ by adding at most $r-1$ auxiliary vertices altogether. For each block of three indices, fix an ordering of its parts. The triples with labels $(u,v,u+v)$ modulo $\ell$, in that order, decompose the complete tripartite graph on those parts into triangles. The Steiner property therefore decomposes all cross-part pairs of the padded vertex set. The padded vertex set has size $q+O(r)$. Each auxiliary vertex belongs to $O(n)$ of the triples just defined, so deleting all auxiliary vertices leaves only $O(nr)$ original cross-part pairs uncovered. For each still uncovered pair, add a triple of original vertices with its third vertex in a part distinct from both parts containing the endpoints. At most $O(nr)$ additional triples are required. This proves~\eqref{eq:cross-cover}.

Let $G$ contain the centre triples and this cross-part cover. Then $xy$ is its unique uncovered pair, and
\begin{equation}\label{eq:target-upper}
 e(G)\le \frac13\binom{q}{2}+\frac23B+O(nr).
\end{equation}
Under any bijection, if the image of $ab$ is different from $xy$, some edge of the full pair-star has an image in $G$, since every such pair is covered in $G$. If the image is $xy$, then the image of $T$ contains an edge of $J$ because $\alpha(J)=r<t$. Both triples obtained from the corresponding pair in $T$ by adjoining $a$ or $b$ belong to $H$. At least one of their images belongs to $G$, according to whether the chosen edge of $J$ belongs to $J_x$ or $J_y$. Hence $H,G$ do not pack.

The pair is nonexceptional. The triple system $H$ has $O(n)$ edges and hence cannot contain a full vertex-star. Moreover, every pair of distinct vertices of $U\setminus T$ is uncovered in $H$. The triple system $G$ has the uncovered pair $xy$. All other pairs are covered, so $e(G)\ge(\binom n2-1)/3$. Together with~\eqref{eq:target-upper}, this gives $e(G)=(1/6+o(1))n^2$, fewer than a full vertex-star. Thus neither system can satisfy the positive-minimum-codegree condition in the pair-star exception, neither contains a full vertex-star, and neither is complete.

Using~\eqref{eq:source-upper}--\eqref{eq:target-upper},
\[
 \frac{e(H)e(G)}{\binom{n}{3}}
 \le 1+\frac{r^2}{n}+\frac2r+O(n^{-2/3})
 =1+3n^{-1/3}+O(n^{-2/3}).
\]
All constants in the construction and the error estimates are absolute. Enlarging one constant gives~\eqref{eq:upperthreshold} for every sufficiently large $n$.
\end{proof}

\subsection{Further questions}\label{sec:discussion}
Corollary~\ref{cor:optimal-mass} determines the leading edge counts and the location of most excess codegrees. A fuller structural description would require information about the two coloured graphs themselves. A stability version of Lemma~\ref{lem:barrier-budget} may help to obtain such a description.

The next additive term also remains open. Our construction gives an upper remainder of $O(n^{7/3})$ after $\binom n3+\tfrac12n^{8/3}$, while the lower bound has remainder $o(n^{8/3})$. It would be interesting to determine this term and whether congruence classes affect it. Extending the product theorem to higher uniformity would require a suitable analogue of the two-colour packing theorem.

\section*{Funding}
The National Natural Science Foundation of China (Nos.\ 12461064,
12061056) and the Ningxia Natural Science Foundation
(No.\ 2023AAC02001) supported this research.

\section*{AI assistance}
We used OpenAI's Codex to explore proof strategies, check
probabilistic estimates, and revise the exposition. The
authors assume responsibility for all content.

\end{document}